\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,
  urlcolor=blue,breaklinks=true,bookmarks=true,bookmarksnumbered=true,
  bookmarksopen=true,bookmarksopenlevel=1,pdflang={en},
  pdftitle={A norm-quasinilpotent operator with transitive commutant
    over non-Archimedean fields},
  pdfauthor={Ziyan Song},
  pdfsubject={Invariant and hyperinvariant subspaces over
    non-Archimedean fields},
  pdfkeywords={invariant subspaces, hyperinvariant subspaces,
    unicellular shifts, non-Archimedean Banach spaces,
    weighted shifts, odometer}]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{question}[theorem]{Question}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\cnull}{c_0}

\title[A transitive commutant over non-Archimedean fields]{A norm-quasinilpotent operator with transitive commutant over non-Archimedean fields}
\author{Ziyan Song}
\date{}
\subjclass[2020]{47A15, 47B37, 46S10}
\keywords{invariant subspaces, hyperinvariant subspaces, unicellular shifts, non-Archimedean Banach spaces, weighted shifts, odometer}

\begin{document}
\begin{abstract}
Over every complete, nontrivially valued non-Archimedean field $K$, we construct a bounded operator $S$ that is norm-quasinilpotent and has no nontrivial closed hyperinvariant subspace. The underlying space is the Bochner space $L^r(\Z_\ell,\mu;\cnull(\Z,K))$, where $\ell$ is any prime and $1\le r<\infty$; no local compactness, finite residue field, or spherical completeness is assumed. The norms decay quadratically, $\|S^n\|\le|\varrho|^{c\lfloor(n+1)^2/4\rfloor}$ for some $\varrho\in K$ with $0<|\varrho|<1$ and some integer $c\ge1$. The proof has three parts. A unicellularity theorem for two-sided weighted shifts on weighted $\cnull$-spaces treats a finite left endpoint by a Neumann series in a power-series algebra, and the infinite left endpoint by an ascent argument on the minimisers of a pairing functional. An explicit solution of the intertwining weight equation over the $\ell$-adic odometer then yields a bounded backward intertwiner $V$ that moves coordinate tails one step to the left. Finally, a fibre decomposition of multiplier-invariant subspaces turns the action of $V$ into a strict descent of the tail labels along odometer orbits, which ergodicity propagates to the whole space. On $L^\infty$ the analogous statement is false: the closure of the range is a proper hyperinvariant subspace. An appendix collects obstructions to carrying the construction into the compactoid setting over non-locally-compact fields.
\end{abstract}

\maketitle

\tableofcontents

\section{Introduction}\label{sec:intro}

The invariant subspace problem asks whether every bounded linear operator on an infinite-dimensional Banach space has a nontrivial closed invariant subspace. Over non-Archimedean fields the answer is negative in general: \'Sliwa \cite{Sliwa2008} answered a question of van Rooij and Schikhof by constructing, on every infinite-dimensional Banach space of countable type, a continuous linear operator without nontrivial closed invariant subspaces. For compactoid operators the picture appears to be different. A recent preprint of \'Sliwa \cite{Sliwa2026}, which we cite as stated and have not verified independently, claims hyperinvariant subspaces under suitable hypotheses; the case it leaves open is that of a quasinilpotent compactoid operator of spectral radius zero over a non-locally-compact field. We return to that problem in Section~\ref{sec:open-problems} and Appendix~\ref{sec:obstructions}, where the operator constructed below is shown not to be compactoid and several natural attempts to make it so are ruled out.

A bounded operator $S$ is \emph{norm-quasinilpotent} if $r(S):=\lim_{n\to\infty}\|S^n\|^{1/n}=0$. A unital operator algebra is \emph{transitive} if its only closed common invariant subspaces are $\{0\}$ and the whole space. For the commutant $\{S\}'$ of a single operator, transitivity is equivalent to the absence of nontrivial closed hyperinvariant subspaces and to \emph{approximate transitivity}: the orbit $\{Ax:A\in\{S\}'\}$ is dense in the whole space for every $x\ne0$.

In the Archimedean setting, the unverified AI-generated preprint \cite{OpenAI293} proposes a norm-quasinilpotent operator on a separable Hilbert space with transitive commutant, built around a backward intertwiner over an ergodic transformation. The present paper shows that the same mechanism works over non-Archimedean fields and works out what has to replace the Hilbert-space tools. The result holds over an arbitrary complete, nontrivially valued non-Archimedean field $K$.

\begin{theorem}[Main Theorem]\label{thm:main}
Let $K$ be a complete, nontrivially valued non-Archimedean field, $\ell$ an arbitrary prime, $\mu$ the Haar probability measure on $\Z_\ell$, and $1\le r<\infty$. On the Bochner space $E_r=L^r(\Z_\ell,\mu;\cnull(\Z,K))$ there exists a bounded linear operator $S$ such that:
\begin{enumerate}
\item $S$ is norm-quasinilpotent; more precisely, there exist $\varrho\in K$ with $0<|\varrho|<1$ and an integer $c_S\ge1$ such that
\[
\|S^n\|\le|\varrho|^{c_S\lfloor(n+1)^2/4\rfloor}\qquad(n\ge1);
\]
\item $S$ has no nontrivial closed hyperinvariant subspace; equivalently, its commutant $\{S\}'$ is transitive.
\end{enumerate}
No assumption of local compactness, finite residue field, or spherical completeness is placed on $K$.
\end{theorem}

The space $E_r$ is not an ultrametric Banach space: its norm satisfies $\|f+g\|_r^r\le\|f\|_r^r+\|g\|_r^r$, and this inequality cannot be replaced by the ultrametric one. It is also not locally $K$-convex, and its dual is trivial, $E_r^*=\{0\}$ (Lemma~\ref{lem:dual-zero}). Thus neither the non-Archimedean Hahn--Banach theorem nor the usual compactoid criteria apply directly on $E_r$, and the paper is arranged around this fact. Section~\ref{sec:fibre} works on genuine ultrametric spaces, the weighted $\cnull$-spaces, and classifies the invariant subspaces of a two-sided weighted shift. Sections~\ref{sec:weights} and \ref{sec:transitivity} return to $E_r$ and use fibrewise norm estimates, almost-everywhere pointwise arguments, and the martingale convergence theorem on $\Z_\ell$.

The operator $S$ is defined fibrewise over the $\ell$-adic odometer $\theta x=x+1$ on $\Z_\ell$ (Section~\ref{sec:weights}). On each fibre it acts as a weighted forward shift, and the weights are chosen so that the uniform bound in Theorem~\ref{thm:main} holds for the fibre shifts and hence for $S$. The integer $c_S$ may be prescribed arbitrarily; it is the constant $c$ in Proposition~\ref{prop:weights}. The proof of Theorem~\ref{thm:main}, given as Theorem~\ref{thm:transitive} in Section~\ref{sec:transitivity}, combines three facts.

First, a fibre shift has no closed invariant subspaces other than $\{0\}$, the whole space, and the coordinate tails (Theorem~\ref{thm:unicellular}). This is where the non-Archimedean analysis is concentrated. If a closed invariant subspace has a finite left endpoint $h$, then it contains a vector with nonzero $h$-th coordinate, and the shift applied to this vector is invertible in a power-series algebra whose multiplication is controlled by the quadratic growth of the weights; its inverse is a Neumann series, and applying it recovers the $h$-th unit vector. If the subspace has no left endpoint, a nonzero annihilator would produce a pairing $\sum_k u_{k+n}z_k$ that vanishes for every $n\ge0$. The ultrametric inequality forces the minimal terms of this sum to occur at least twice, and a combinatorial argument then produces, from each value of $n$ at which the minimum is attained, a strictly larger one. This contradicts the quadratic lower bound on the weights, which bounds such $n$ from above.

Second, the intertwining weight equation over the odometer has an explicit solution. It gives a bounded backward intertwiner $V$ that shifts coordinate tails one step to the left while moving the fibre along $\theta$ (Proposition~\ref{prop:weights}).

Third, every closed subspace of $E_r$ invariant under all scalar multipliers has a fibre decomposition $M=\{f\in E_r:f(x)\in M_x\text{ a.e.}\}$ (Theorem~\ref{thm:decomp}). Applied to a hyperinvariant subspace, this decomposition assigns to almost every $x$ a tail label $s(x)$. Since $V$ lowers the label by one, the label cannot be finite on a set of positive measure. It is $-\infty$ on a set of positive measure, since otherwise the subspace would be zero. The intertwiner $V$ transports functions supported on this set to functions supported on its forward images under $\theta$, and ergodicity makes these images cover a conull set. Hence the subspace is $E_r$.

Proposition~\ref{prop:linfty} shows that the restriction $r<\infty$ is necessary: on $E_\infty$ the closure of the range of $S$ is a proper closed hyperinvariant subspace. Appendix~\ref{sec:obstructions} is independent of the main proof and records obstructions delimiting the compactoid problem of \cite{Sliwa2026}.

Throughout the paper, $K$ denotes a complete, nontrivially valued non-Archimedean field, and we fix $\varrho\in K$ with $0<|\varrho|<1$. In the classical model $K=\Q_p$, the prime $p$ plays two separate roles: it determines both the odometer base $\Z_p$ and the valuation scale. We decouple them by letting $\ell$ be an arbitrary prime for the base $\Z_\ell$ while keeping all weights as integer powers of $\varrho$. This leaves all decay estimates unchanged up to the constant $-\log|\varrho|$.

The one place where a functional-analytic separation theorem is used is the proof of Theorem~\ref{thm:unicellular}, and there it is applied to a quotient of a weighted $\cnull$-space, which is of countable type. Such quotients are polar over every complete nontrivially valued field \cite[\S4.2]{PerezGarciaSchikhof2010}, so spherical completeness is never needed. Remark~\ref{rem:spherical-comparison} compares this with Ingleton's theorem and with passage to a spherical completion.

\section{The fibre criterion}\label{sec:fibre}

\subsection{Weighted sequence spaces}

Let $w=(w_j)_{j\in\Z}$ be a sequence of positive real numbers and put $f(j)=\log w_j$. Consider the weighted $\cnull$-space
\[
E_w=\{z\in K^{\Z}: w_j|z_j|\to0\ \text{as }|j|\to\infty\},
\qquad \|z\|=\sup_{j\in\Z} w_j|z_j|.
\]
Each coordinate functional is continuous with $|z_j|\le\|z\|/w_j$, and the finitely supported sequences form a dense subspace of $E_w$. Let $e_j$ denote the $j$-th standard unit vector and, for $h\in\Z$, let
\[
T_h=\{z\in E_w: z_j=0\ \text{for all }j<h\}
\]
be the corresponding closed tail subspace. Let $R$ denote the formal right shift given by $(Rz)_{j+1}=z_j$. Under hypothesis (W1) below, $R$ defines a bounded operator on $E_w$ satisfying $RT_h\subset T_{h+1}\subset T_h$ (the first inclusion is generally strict).

The topological dual $E_w^*$ admits an explicit description over any complete field $K$: a functional $\varphi$ belongs to $E_w^*$ if and only if $\varphi(z)=\sum_{j\in\Z}u_jz_j$ for a sequence $u=(u_j)_{j\in\Z}$ in $K$ with $\sup_j |u_j|/w_j<\infty$. Indeed, given $\varphi\in E_w^*$, set $u_j=\varphi(e_j)$; then $|u_j|\le\|\varphi\|w_j$, so $u_jz_j\to0$ for every $z\in E_w$. By completeness of $K$ the series $\sum_j u_jz_j$ converges, agrees with $\varphi$ on finitely supported vectors, and hence coincides with $\varphi$ on all of $E_w$ by continuity and density. The converse follows immediately from the ultrametric inequality.

\begin{definition}\label{def:weight}
A weight $w=(w_j)_{j\in\Z}$ is \emph{quadratically regular} if, writing $A_j=f(j)-f(j+1)$ for the increments of $f=\log w$, there exist constants $c>0$, $\kappa>0$, and $C\in\R$ such that:
\begin{enumerate}
\item[(W1)] $A_{j+1}-A_j\ge c$ for every $j\ge0$, and $A_{j-1}-A_j\ge c$ for every $j\le-1$;
\item[(W2)] $\min_{k\in\Z}[f(k)-f(k+n)]\ge \kappa n^2 - Cn$ for every $n\ge1$.
\end{enumerate}
\end{definition}

Condition (W1) implies that $A_j\to+\infty$ as $|j|\to\infty$. Consequently, for each fixed $n\ge1$, $f(k)-f(k+n)=\sum_{t=0}^{n-1}A_{k+t}\to+\infty$ as $|k|\to\infty$, so the minimum in (W2) is indeed attained. The model example is $f(j)=-aj|j|$ with $a>0$, for which $c=2a$ and $\min_k[f(k)-f(k+n)]=\frac{a}{2}n^2+O(1)$, attained near $k=-n/2$. Weights satisfying (W1)--(W2) need not be monotone; adding any linear term $Cj$ to $f$ preserves both conditions.

Under (W1), $w_{j+1}/w_j=\exp(-A_j)\to0$ as $|j|\to\infty$, so $R$ is bounded on $E_w$. In fact, the finite-rank input truncations $R_Nz=\sum_{|j|\le N}z_je_{j+1}$ satisfy
\[
\|R-R_N\|=\sup_{|j|>N}\frac{w_{j+1}}{w_j}=\sup_{|j|>N}\exp(-A_j)\longrightarrow0\qquad(N\to\infty),
\]
so $R$ is a norm limit of finite-rank operators. Moreover, by (W2),
\[
\|R^n\|=\sup_{k\in\Z}\frac{w_{k+n}}{w_k}=\exp\Bigl(-\min_{k\in\Z}[f(k)-f(k+n)]\Bigr)\le\exp(-\kappa n^2+Cn)
\]
for every $n\ge1$, so $R$ is norm-quasinilpotent.

\begin{theorem}\label{thm:unicellular}
If $w$ is quadratically regular, then the closed $R$-invariant subspaces of $E_w$ are precisely $\{0\}$, $E_w$, and the tail subspaces $T_h$ ($h\in\Z$).
\end{theorem}

For a nonzero closed $R$-invariant subspace $M\subset E_w$, set
\[
h(M)=\inf\{j\in\Z:\exists z\in M\text{ with }z_j\ne0\}\in\Z\cup\{-\infty\}.
\]
The proof splits according to whether $h(M)$ is finite or $-\infty$.

\subsection{Finite left endpoint}

\begin{proposition}\label{prop:finite}
Let $w$ satisfy \textup{(W1)}, and let $M\subset E_w$ be a nonzero closed $R$-invariant subspace. If $h(M)=h$ is finite, then $M=T_h$.
\end{proposition}

\begin{proof}
We have $M\subset T_h$ and there exists $z\in M$ with $z_h\ne0$. Since $R^ke_h=e_{h+k}$ for all $k\ge0$ and finitely supported vectors are dense in $T_h$, it suffices to show that $e_h\in M$.

Set $F(t)=f(h+t)$ and $D_t=F(t)-F(t+1)=A_{h+t}$ for $t\ge0$, and consider the weighted power-series space
\[
\mathcal A_h=\{p=(p_i)_{i\ge0}\in K^{\Z_{\ge0}}:|p_i|w_{h+i}\to0\},
\qquad\|p\|_h=\sup_{i\ge0}|p_i|w_{h+i},
\]
equipped with the Cauchy convolution product $(p*q)_m=\sum_{i=0}^m p_iq_{m-i}$. We first establish the pairwise estimate
\begin{equation}\label{eq:pairwise}
F(x+y)\le F(x)+F(y)-F(0)-cxy+C_2\qquad(x,y\ge1),
\end{equation}
where $c$ is the constant from (W1) and $C_2$ depends only on $h$, $c$, and the finitely many increments $A_j$ near $h$. Setting $\phi=F-F(0)$, we have
\[
\phi(x+y)-\phi(x)-\phi(y)=-\sum_{s=0}^{y-1}\bigl(D_{x+s}-D_s\bigr).
\]
Let $T_0=\max(0,-h)$. For every $s\ge T_0$, we have $h+s\ge0$, so telescoping (W1) gives $D_{x+s}-D_s\ge cx$. For the finitely many $s<T_0$, choose $C_1\ge0$ large enough that $D_{x+s}-D_s\ge cx-C_1$ for all $x\ge1$: if $x+s\ge T_0$, then $D_{x+s}\ge D_{T_0}+c(x+s-T_0)$ while $D_s$ ranges over a finite set; if $x+s<T_0$, only finitely many pairs $(x,s)$ occur. Summing over $0\le s\le y-1$ gives $\sum_{s=0}^{y-1}(D_{x+s}-D_s)\ge cxy-C_1T_0$, which is \eqref{eq:pairwise} with $C_2=C_1T_0$. (No linear or asymptotic upper bound on $A_j$ is used.)

From \eqref{eq:pairwise} with $x=i$ and $y=m-i$ ($0<i<m$), together with the value $-F(0)$ at $i\in\{0,m\}$, we obtain
\[
C_h:=\max\Bigl(0,\sup_{m\ge0,\,0\le i\le m}\bigl[F(m)-F(i)-F(m-i)\bigr]\Bigr)<\infty.
\]
By the ultrametric inequality, for $p,q\in\mathcal A_h$,
\[
|(p*q)_m|w_{h+m}\le e^{C_h}\max_{0\le i\le m}a_ib_{m-i},
\]
where $a_i=|p_i|w_{h+i}\to0$ and $b_i=|q_i|w_{h+i}\to0$. Splitting the maximum at $i\le m/2$ and $i>m/2$ and using the boundedness of $(a_i)$ and $(b_i)$ shows that $\max_{0\le i\le m}a_ib_{m-i}\to0$ as $m\to\infty$. Hence $p*q\in\mathcal A_h$ and $\|p*q\|_h\le e^{C_h}\|p\|_h\|q\|_h$. Since $\mathcal A_h$ is complete, the equivalent norm $p\mapsto e^{C_h}\|p\|_h$ makes it a commutative unital Banach algebra in which the polynomials are dense (with unit $e_0$, the sequence $(1,0,0,\dots)$). The unit has norm $e^{C_h+F(0)}\ge1$ in this normalization; this is harmless, since only the submultiplicativity of the normalized norm is used below. This is the non-Archimedean counterpart of Grabiner's power-series algebra method \cite{Grabiner1975,Grabiner1982}.

Now write $Z_i=z_{h+i}$ ($i\ge0$), so $Z\in\mathcal A_h$ and $Z=z_he_0+q$ with $q$ supported on $i\ge1$. Iterating \eqref{eq:pairwise} by induction on $n$ (merging the first two summands at each step) yields, for any integers $i_1,\dots,i_n\ge1$ summing to $m$,
\begin{align*}
F(m)-\sum_{j=1}^n F(i_j)
&\le -(n-1)F(0)-c\sum_{1\le a<b\le n} i_ai_b + (n-1)C_2\\
&\le -\frac{c}{2}n(n-1)+O(n).
\end{align*}
Applying the ultrametric inequality to the $n$-fold convolution $q^n$ and bounding each factor by $|q_{i_j}|\le\|q\|_h/w_{h+i_j}$, we get
\[
\|q^n\|_h\le \|q\|_h^n \exp\Bigl(-\frac{c}{2}n(n-1)+O(n)\Bigr).
\]
In particular, $\|(z_h^{-1}q)^n\|_h\to0$ regardless of the size of $|z_h|^{-1}$. Thus $e_0+z_h^{-1}q$, and therefore $Z=z_h(e_0+z_h^{-1}q)$, is invertible in $\mathcal A_h$ via its Neumann series.

Finally, define $\Phi:\mathcal A_h\to E_w$ by
\[
\Phi(p)_{h+m}=\sum_{i=0}^m p_iz_{h+m-i}\quad(m\ge0),
\qquad \Phi(p)_j=0\quad(j<h).
\]
The same convolution estimate and tail-splitting argument show that $\Phi$ maps $\mathcal A_h$ boundedly into $E_w$. For every polynomial $p$, we have $\Phi(p)=p(R)z\in M$. By density of polynomials in $\mathcal A_h$ and closedness of $M$, it follows that $\Phi(p)\in M$ for all $p\in\mathcal A_h$. Taking $p=Z^{-1}$ gives $\Phi(Z^{-1})_{h+m}=(Z^{-1}*Z)_m=\delta_{m0}$, so $e_h=\Phi(Z^{-1})\in M$.
\end{proof}

\subsection{Infinite left endpoint: attainer ascent}

Suppose $w$ is quadratically regular, $z\in E_w$ and $u\in E_w^*$ are nonzero (identifying $u$ with its representing sequence $(u_j)_{j\in\Z}$), and they satisfy the annihilating-pair equations
\begin{equation}\label{eq:annihilating}
c_n:=\sum_{k\in\Z}u_{k+n}z_k=0\qquad(n\ge0).
\end{equation}
For each fixed $n\ge0$, the series \eqref{eq:annihilating} converges in the complete field $K$: since $A_j$ is bounded below by (W1), the ratio $w_{k+n}/w_k=\exp(-\sum_{t=0}^{n-1}A_{k+t})$ is bounded in $k$, so $|u_{k+n}z_k|\le(\sup_j|u_j|/w_j)(w_{k+n}/w_k)w_k|z_k|\to0$ as $|k|\to\infty$.

Replacing $z$ and $u$ by $\varrho^az$ and $\varrho^bu$ for sufficiently large integers $a,b\ge0$ preserves \eqref{eq:annihilating} and the supports of $z$ and $u$, while ensuring that
\begin{equation}\label{eq:unit-scale}
\sup_{k\in\Z} w_k|z_k|\le1\qquad\text{and}\qquad\sup_{k\in\Z}\frac{|u_k|}{w_k}\le1.
\end{equation}
(Equality need not be attainable, as the norms need not lie in the value group of $K$; only the upper bound $1$ is needed.) Using the convention $-\log 0=+\infty$, set
\[
\alpha(k)=-\log|z_k|-f(k)\ge0,
\qquad
\beta(k)=-\log|u_k|+f(k)\ge0,
\]
and for $n\ge1$ define
\begin{align*}
E_n(k)&=\alpha(k)+\beta(k+n)+f(k)-f(k+n)=-\log|u_{k+n}z_k|,\\
\mu_n&=\min_{k\in\Z} E_n(k).
\end{align*}
For each fixed $n\ge1$, $E_n(k)\ge f(k)-f(k+n)=\sum_{t=0}^{n-1}A_{k+t}\to+\infty$ as $|k|\to\infty$ by (W1), so either $\mu_n=+\infty$ (when $u_{k+n}z_k=0$ for all $k$) or the minimum $\mu_n$ is attained.

If $\mu_n<\infty$, then the minimum of $E_n$ must be attained at least twice. Indeed, if $k_0$ were the unique minimiser, then every other summand in \eqref{eq:annihilating} would have strictly smaller absolute value while tending to $0$ as $|k|\to\infty$; the ultrametric inequality would then force $|c_n|=|u_{k_0+n}z_{k_0}|>0$, contradicting $c_n=0$. This double-minimum property plays the role occupied by phase cancellation and convex envelopes in the Archimedean theory \cite{Domar1981,Atzmon1984}.

Set $s=\inf_{n\ge1}\mu_n/n$. By (W2), $\mu_n\ge\kappa n^2-Cn$, so $\mu_n/n\ge\kappa n-C\to+\infty$ as $n\to\infty$; in particular $s\ge\kappa-C$ (note that $s$ may be negative). If $s<\infty$, then $\mu_n/n>s$ for all sufficiently large $n$, so the infimum is attained by some integer $n\ge1$ satisfying $\mu_n=sn<\infty$. We call such an $n$ an \emph{attainer}.

\begin{lemma}[Attainer ascent]\label{lem:ascent}
Let $w$ be quadratically regular, and let $z\in E_w$ and $u\in E_w^*$ be nonzero, scaled to satisfy \eqref{eq:unit-scale}, and obeying \eqref{eq:annihilating}. If $s=\inf_{n\ge1}\mu_n/n<\infty$, then for every attainer $n\ge1$ there exists a strictly larger attainer.
\end{lemma}

\begin{proof}
Let $n\ge1$ be an attainer, so $\mu_n=sn<\infty$. By the double-minimum property, there exist two distinct minimisers $k_1<k_0$ of $E_n$. Write $m_i=k_i+n$ ($i=0,1$) and $d=k_0-k_1\ge1$. Consider the cross pairings
\[
X=E_{n+d}(k_1),
\qquad
Y=\alpha(k_0)+\beta(m_1)+f(k_0)-f(m_1).
\]
Since $z_{k_i}\ne0$ and $u_{m_i}\ne0$ for $i=0,1$, the numbers $\alpha(k_i)$ and $\beta(m_i)$ are all finite; regrouping terms yields $X+Y=E_n(k_1)+E_n(k_0)=2sn$ with no $\infty-\infty$ ambiguity.

We first rule out $d>n$. Suppose for contradiction that $L:=d-n>0$, so that $k_1<m_1<k_0<m_0$. Because $X\ge\mu_{n+d}\ge s(n+d)$, the identity $X+Y=2sn$ implies $Y\le-sL$. Since $\alpha,\beta\ge0$, it follows that
\[
f(m_1)-f(k_0)=\sum_{j=m_1}^{k_0-1}A_j\ge sL.
\]
On the other hand, nonnegativity of $\alpha,\beta$ together with $E_n(k_i)=sn$ gives
\[
\sum_{t=0}^{n-1}A_{k_0+t}\le sn
\qquad\text{and}\qquad
\sum_{t=0}^{n-1}A_{k_1+t}\le sn.
\]
Take any index $j$ with $m_1\le j<k_0$.
\begin{itemize}
\item If $j\ge0$, then every $k_0+t$ ($0\le t\le n-1$) satisfies $k_0+t>j\ge0$, so (W1) gives $A_{k_0+t}\ge A_j+c(k_0+t-j)\ge A_j+c$. Summing over $t$ yields $n(A_j+c)\le sn$.
\item If $j<0$, then every $k_1+t$ ($0\le t\le n-1$) satisfies $k_1+t\le m_1-1<j\le-1$, so (W1) on the negative half-line gives $A_{k_1+t}\ge A_j+c(j-k_1-t)\ge A_j+c$. Summing over $t$ again yields $n(A_j+c)\le sn$.
\end{itemize}
In either case $A_j\le s-c$ for all $m_1\le j<k_0$, whence $\sum_{j=m_1}^{k_0-1}A_j\le(s-c)L<sL$, a contradiction. Thus $d\le n$.

If $d<n$, then $Y=E_{n-d}(k_0)\ge\mu_{n-d}\ge s(n-d)$, while $X\ge\mu_{n+d}\ge s(n+d)$. Since $X+Y=2sn$, equality must hold in both inequalities; in particular $\mu_{n+d}=s(n+d)$, so $n+d>n$ is an attainer.

If $d=n$, then $m_1=k_0$ and $Y=\alpha(k_0)+\beta(k_0)\ge0$, while $X=E_{2n}(k_1)\ge\mu_{2n}\ge2sn$. Together with $X+Y=2sn$ this forces $Y=0$ and $\mu_{2n}=2sn$, so $2n>n$ is an attainer.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:unicellular}]
Let $M\subset E_w$ be a nonzero closed $R$-invariant subspace. If $h(M)$ is finite, then Proposition~\ref{prop:finite} yields $M=T_{h(M)}$.

Assume now that $h(M)=-\infty$, and suppose for contradiction that $M\subsetneq E_w$. The quotient Banach space $E_w/M$ is nonzero and of countable type, because the images of the basis vectors $e_j$ ($j\in\Z$) span a dense subspace. Every Banach space of countable type over a complete nontrivially valued non-Archimedean field is polar, so its dual separates points \cite[\S4.2]{PerezGarciaSchikhof2010}; see also \cite{PerezGarcia2015}. Lifting a nonzero continuous linear functional on $E_w/M$ yields a nonzero annihilator $u\in M^\perp\subset E_w^*$.

Pick $m\in\Z$ with $u_m\ne0$. Since $h(M)=-\infty$, there exist $z\in M$ and $k<m$ such that $z_k\ne0$; put $n_0=m-k\ge1$. Invariance of $M$ under $R$ implies that \eqref{eq:annihilating} holds for the pair $(z,u)$. Scaling $z$ and $u$ by sufficiently high powers $\varrho^a$ and $\varrho^b$ ($a,b\ge0$) produces a nonzero pair satisfying \eqref{eq:unit-scale} and \eqref{eq:annihilating} with $u_{k+n_0}z_k\ne0$. Hence $\mu_{n_0}<\infty$, so $s=\inf_{n\ge1}\mu_n/n<\infty$ and at least one attainer exists. By Lemma~\ref{lem:ascent}, there is a strictly increasing sequence of attainers. However, (W2) gives $\kappa n^2-Cn\le\mu_n=sn$ for every attainer $n$, which bounds $n$ from above. This contradiction shows that $M=E_w$.
\end{proof}

\begin{remark}\label{rem:spherical-comparison}
Over a spherically complete field $K$, the nonzero annihilator $u\in M^\perp$ in the proof of Theorem~\ref{thm:unicellular} can be obtained directly from Ingleton's Hahn--Banach theorem \cite{Ingleton1952,Schikhof1984} without invoking polarity of countable-type quotients. Note that passing to a spherical completion $L$ of $K$ \cite{Schikhof1984} does not by itself bypass the arguments over $K$: if $M_L$ denotes the closed $L$-linear span of $M$ in $E_{w,L}$, then the spherically complete classification gives $M_L\in\{0,T_h^L,E_{w,L}\}$, from which $M_L=T_h^L$ forces $h(M)=h$ (still requiring Proposition~\ref{prop:finite} over $K$) and $M_L=E_{w,L}$ forces $h(M)=-\infty$ (still requiring the polarity argument over $K$). Note also that once a scaled annihilating pair is supplied, Lemma~\ref{lem:ascent} uses only $\alpha,\beta\ge0$, (W1), and (W2); unlike generating-function or Berkovich-space approaches, it requires no decay rate for $\alpha(k)$ and avoids the familiar boundary difficulty that $|\zeta-1|=1$ for all $|\zeta|<1$.
\end{remark}

\section{The weight equation over the \texorpdfstring{$\ell$}{ell}-adic odometer}\label{sec:weights}

Equip $\Z_\ell$ with its Haar probability measure $\mu$ and consider the $\ell$-adic odometer $\theta x=x+1$, which is measure-preserving and ergodic for $\mu$ \cite{Walters1982}. On the fibre $\cnull(\Z,K)$ we define families of weighted forward and backward shifts by
\[
S_xe_j=\beta_j(x)e_{j+1},
\qquad
V_xe_j=b_j(x)e_{j-1},
\]
and assemble them into global operators
\begin{align*}
(Sf)(x)&=S_xf(x),\\
(Vf)(\theta x)&=V_xf(x)
\qquad\bigl(\text{i.e.\ }(Vf)(y)=V_{\theta^{-1}y}f(\theta^{-1}y)\bigr).
\end{align*}
These operators act on the Bochner spaces
$E_\infty:=L^\infty_{\mathrm{ess}}(\Z_\ell,\mu;\cnull(\Z,K))$ and
$E_r:=L^r(\Z_\ell,\mu;\cnull(\Z,K))$ ($1\le r<\infty$), consisting of equivalence classes modulo equality a.e.\ of strongly measurable representatives (a.e.\ limits of simple functions, hence essentially separably valued) with finite essential supremum $\|f\|_\infty=\operatorname{ess\,sup}_x\|f(x)\|$ and finite norm $\|f\|_r=\bigl(\int_{\Z_\ell}\|f(x)\|^r\,d\mu\bigr)^{1/r}$, respectively. Likewise, $L^\infty(\Z_\ell,K)$ denotes the a.e.\ quotient of essentially bounded strongly measurable $K$-valued functions. We define operators on representatives and verify below that they respect a.e.\ equivalence classes.

For $h\in\Z$, let $T_h=\{v\in\cnull(\Z,K):v_j=0\text{ for all }j<h\}$ be the fibre tail subspace. Evaluating $VS$ and $SV$ on $e_j$ at the output fibre $\theta x$ gives
\[
S_{\theta x}V_xe_j=b_j(x)\beta_{j-1}(\theta x)e_j,
\qquad
V_xS_xe_j=\beta_j(x)b_{j+1}(x)e_j.
\]
Hence $VS=SV$ holds if and only if the weight equation
\begin{equation}\label{eq:star}
b_{j+1}(x)\beta_j(x)=b_j(x)\beta_{j-1}(\theta x)
\qquad(j\in\Z,\ \text{a.e.\ }x)
\end{equation}
is satisfied. Once $\beta$ is prescribed, \eqref{eq:star} determines a solution $\tilde b_j(x)$ recursively from $\tilde b_0(x)=1$. The task is to design $\beta$ so that each fibre shift $S_x$ is unicellular while $\sup_j|\tilde b_j(x)|<\infty$ for a.e.\ $x$.

\begin{proposition}\label{prop:weights}
For every integer $c\ge1$, there exist weights $\beta_j(x)=\varrho^{A_j(x)}\in K^\times$ with $A_j(x)\in\Z$ locally constant in $x$ for each fixed $j$, together with measurable functions $b_j:\Z_\ell\to K$ satisfying \eqref{eq:star} everywhere, such that:
\begin{enumerate}
\item $A_j(x)\ge c|j|$ for all $j\in\Z$ and $x\in\Z_\ell$, and uniformly in $x$,
\[
\sum_{k=0}^{n-1}A_k(x)=\frac{c}{2}n(n+1)+O(n^{5/4}),
\qquad
\sum_{k=1}^{n}A_{-k}(x)=\frac{c}{2}n(n+1)+O(n^{5/4});
\]
each fibre shift $S_x$ is unicellular (via a diagonal conjugation to a weighted $c_0$-shift) and satisfies $\|S_x^n\|\le|\varrho|^{c\lfloor(n+1)^2/4\rfloor}$, yielding the same norm bound for $S^n$ on $L^\infty_{\mathrm{ess}}$ and $E_r$.
\item $|b_j(x)|\le1$ for all $j$ and $x$; writing $X_*:=\Z_\ell\setminus\Z$, we have $b_j(x)\ne0$ on $X_*$, $b_j(x)=0$ on the null $\theta$-invariant set $\Z$, and $\overline{V_xT_h}=T_{h-1}$ for all $x\in X_*$ and $h\in\Z$.
\item The operators $S$, $V$, and scalar multiplication $M_g$ ($g\in L^\infty(\Z_\ell,K)$) are bounded on both $L^\infty_{\mathrm{ess}}(\Z_\ell,\mu;\cnull(\Z,K))$ and $E_r$ ($1\le r<\infty$), with $\|V\|\le1$.
\end{enumerate}
\end{proposition}

\begin{proof}
Fix an integer $D>c$. Write $N_m=\ell^m$ and let $T_m(x)=x\bmod\ell^m\in\{0,\dots,\ell^m-1\}$. Define block boundaries $L_0=1$ and $L_m=\ell^{4m}$ for $m\ge1$, blocks $I_m=\{k\in\Z:L_{m-1}\le k<L_m\}$, and offsets $J_1=0$, $J_{m+1}=J_m+DN_m$. For $k\in I_m$ set
\begin{align*}
A_k^+(x)&=c(k+1)+J_m+DT_m(x),\\
A_k^-(x)&=c(k+1)+J_m+D\bigl(N_m-1-T_m(x)\bigr),
\end{align*}
and put $A_0^\pm(x)=c$. Define
\[
A_j(x)=\begin{cases}
A_j^+(x) & (j\ge0),\\
A_{-j-1}^-(x) & (j<0),
\end{cases}
\qquad
\beta_j(x)=\varrho^{A_j(x)}\in K^\times.
\]
(Taking $\beta_j$ to be integer powers of $\varrho$ ensures that the weights lie in $K$.) On each block $I_m$, we have $J_m=O(\ell^m)$ and $0\le T_m(x)<\ell^m$, while $k\ge L_{m-1}=\ell^{4m-4}$; thus $J_m+DT_m(x)=O(k^{1/4})$ uniformly in $x$. Consequently, $A_k^\pm(x)=c(k+1)+O(k^{1/4})$ uniformly in $x$, which gives the cumulative asymptotics in (1) upon summation. Moreover, $A_i(x)\ge c\max(i+1,-i)$ for all $i$ and $x$. Since the lower bounds take the values $\dots,2c,c,c,2c,\dots$ around the seam $i=-1,0$, every window of length $n$ satisfies
\[
\sum_{i=k}^{k+n-1}A_i(x)\ge c\lfloor(n+1)^2/4\rfloor.
\]
Hence $\|S_x^n\|\le|\varrho|^{c\lfloor(n+1)^2/4\rfloor}$ for every $x$, and $A_j(x)\ge c|j|$.

To establish unicellularity of $S_x$, conjugate diagonally: set $d_0(x)=1$, $d_{j+1}(x)=\beta_j(x)d_j(x)$ for $j\ge0$, and $d_{-n}(x)=\bigl(\prod_{i=-n}^{-1}\beta_i(x)\bigr)^{-1}$ for $n\ge1$. Setting $w_j(x)=|d_j(x)|$ and $(\mathcal D_xz)_j=d_j(x)z_j$ defines a surjective isometry $\mathcal D_x:E_{w(x)}\to\cnull(\Z,K)$ satisfying $S_x\mathcal D_x=\mathcal D_xR$. The increments of $f_x(j)=\log w_j(x)$ are
\[
f_x(j)-f_x(j+1)=-\log|\beta_j(x)|=A_j(x)(-\log|\varrho|).
\]
Inside each block $I_m$, $A_k^\pm(x)$ increases by $c$ per step. At a block boundary $k=L_m-1\to L_m$, writing $d_m\in\{0,\dots,\ell-1\}$ for the $m$-th $\ell$-adic digit of $x$ (so $T_{m+1}(x)=T_m(x)+d_m\ell^m$), the increment is $c+D(1+d_m)N_m$ for $A^+$ and $c+D(\ell-d_m)N_m$ for $A^-$, both at least $c$. For the step $k=0\to1$, the increments are $c+DT_1(x)$ and $c+D(\ell-1-T_1(x))$, again at least $c$. Thus $A_{j+1}(x)-A_j(x)\ge c$ for $j\ge0$ and $A_{j-1}(x)-A_j(x)\ge c$ for $j\le-1$, so $w(x)$ satisfies (W1) with step $c(-\log|\varrho|)$. Furthermore,
\begin{align*}
\min_{k\in\Z}[f_x(k)-f_x(k+n)]
&=(-\log|\varrho|)\min_{k\in\Z}\sum_{i=k}^{k+n-1}A_i(x)\\
&\ge c\lfloor(n+1)^2/4\rfloor(-\log|\varrho|)
\ge\frac{c}{4}n^2(-\log|\varrho|),
\end{align*}
so (W2) holds with $\kappa=\frac{c}{4}(-\log|\varrho|)$ and $C=0$. Theorem~\ref{thm:unicellular} therefore applies to every fibre $S_x$.

Next, we compute the drift $\Delta A_k(x):=A_k(\theta x)-A_k(x)$. Since $T_m(\theta x)-T_m(x)$ equals $1$ when $T_m(x)<\ell^m-1$ and equals $-(\ell^m-1)$ otherwise, we have for $k\in I_m$,
\[
\Delta A_k^+(x)=D-DN_m\mathbf 1_{\{T_m(x)=\ell^m-1\}},
\qquad
\Delta A_k^-(x)=-\Delta A_k^+(x),
\]
and $\Delta A_0(x)=0$. For negative indices $j<0$, putting $t=-j-1\ge0$ yields $\Delta A_j(x)=\Delta A_t^-(x)$ (with $\Delta A_{-1}(x)=0$). A point $x\in\Z_\ell$ experiences wraparound $T_m(x)=\ell^m-1$ at infinitely many levels $m$ if and only if $x=-1$. Hence every $x\in X_*=\Z_\ell\setminus\Z$ has only finitely many wraparound blocks, so there exists a finite constant $C(x)\ge0$ such that
\[
\sum_{k=0}^{n-1}\Delta A_k(x)\ge Dn-C(x),
\qquad
\sum_{k=-q}^{-1}\Delta A_k(x)=\sum_{t=0}^{q-1}\Delta A_t^-(x)\le -Dq+C(x)
\]
for all $n,q\ge1$.

Solving \eqref{eq:star} recursively from $\tilde b_0(x)=1$ gives
\[
\tilde b_{j+1}(x)=\tilde b_j(x)\frac{\beta_{j-1}(\theta x)}{\beta_j(x)}.
\]
Thus $\tilde b_j(x)=\varrho^{e_j(x)}$, where $e_0=0$ and
\[
e_{j+1}(x)-e_j(x)=A_{j-1}(\theta x)-A_j(x).
\]
Telescoping from $0$ yields
\begin{align*}
e_n(x)&=\sum_{i=0}^{n-2}\Delta A_i(x)+A_{-1}(\theta x)-A_{n-1}(x)\\
&\ge(D-c)n-C(x)-O(n^{1/4}),\\
-e_{-n}(x)&=\sum_{j=-n}^{-2}\Delta A_j(x)+A_{-n-1}(\theta x)-A_{-1}(x)\\
&\le-(D-c)n+C(x)+O(n^{1/4}),
\end{align*}
for all $n\ge1$ and $x\in X_*$, since $A_{\pm n}(x)=cn+O(n^{1/4})$. Each $e_j$ is locally constant, since $A_{j-1}\circ\theta$ and $A_j$ are. Because $D>c$, we obtain $e_j(x)\to+\infty$ as $|j|\to\infty$ for every $x\in X_*$, so the minimum over $j$ is attained and
\[
s(x):=\max\Bigl(0,-\min_{j\in\Z}e_j(x)\Bigr)\in\Z_{\ge0}\qquad(x\in X_*)
\]
is well defined. It is measurable because $\{x\in X_*:s(x)\le S\}=\bigcap_{j\in\Z}\{x\in X_*:e_j(x)\ge -S\}$ for every $S\ge0$ is a countable intersection of locally constant sets. Define
\[
b_j(x)=\begin{cases}
\varrho^{s(x)}\tilde b_j(x) & (x\in X_*),\\
0 & (x\in\Z).
\end{cases}
\]
(Because the wraparound losses in $s(x)$ grow without bound near $x=-1$, the functions $b_j$ are measurable rather than continuous, and are set to $0$ on the countable null set $\Z$.) Each $b_j$ is measurable, satisfies $|b_j(x)|\le1$ everywhere and $b_j(x)\ne0$ on $X_*$, and obeys \eqref{eq:star} everywhere (both sides vanish on $\Z$). For $x\in X_*$ and $h\in\Z$, clearly $V_xT_h\subset T_{h-1}$; conversely, every basis vector $e_{j-1}$ with $j\ge h$ satisfies $e_{j-1}=V_x(b_j(x)^{-1}e_j)\in V_xT_h$. By density of finitely supported sequences, $\overline{V_xT_h}=T_{h-1}$ (and similarly $\overline{V_x\cnull(\Z,K)}=\cnull(\Z,K)$). This proves (2).

Finally, we verify (3). Since $\|S_x\|\le|\varrho|^c$, $\|S_x^n\|\le|\varrho|^{c\lfloor(n+1)^2/4\rfloor}$, and $\|V_x\|\le1$ for all $x$, and since $\theta$ preserves $\mu$ and null sets, the claimed norm estimates follow once we check that $S$, $V$, and $M_g$ preserve strong measurability (including essential separability of the range) and respect a.e.\ equality. For a simple function $f$, write the output explicitly:
\begin{itemize}
\item $Sf$ is a finite sum of terms $\mathbf 1_E(y)S_yv$ ($v\in\cnull(\Z,K)$); finite-coordinate truncations of $v$ converge uniformly in $y$ because $|\beta_j(y)|\le1$, and each truncation is a finite sum of measurable scalar functions times the fixed basis vectors $e_{j+1}$.
\item $Vf$ is a finite sum of terms $\mathbf 1_{\theta E}(y)V_{\theta^{-1}y}v$; since $|b_j|\le1$, coordinate truncation again converges uniformly in $y$, and each truncation is a finite sum of measurable functions $y\mapsto b_j(\theta^{-1}y)$ times $e_{j-1}$.
\item Choosing a representative of $g$ bounded everywhere by $\|g\|_\infty$, $M_gf$ is a finite sum of terms $(g\mathbf 1_E)(y)v$; coordinate truncation converges uniformly in $y$ with remainder bounded by $\|g\|_\infty$ times the tail norm of $v$, giving $\|M_g\|\le\|g\|_\infty$.
\end{itemize}
Thus $Sf$, $Vf$, and $M_gf$ are strongly measurable with separable range whenever $f$ is simple. A general strongly measurable representative $f$ is the limit of a sequence of simple functions $f_n$ outside a null set $N$. By fibrewise continuity, $Sf_n\to Sf$ and $M_gf_n\to M_gf$ outside $N$, while $Vf_n\to Vf$ outside the null set $\theta N$. In each case, the limit takes values outside a null set in the closed linear span of countably many separable subspaces, hence is strongly measurable. Changing the representative of $f$ on a null set $N'$ modifies $Sf$ and $M_gf$ only on $N'$ and $Vf$ only on $\theta N'$, so all three operators descend to bounded operators on $L^\infty_{\mathrm{ess}}$ and $E_r$.
\end{proof}

The space $E_r$ ($1\le r<\infty$) has no nonzero continuous linear functionals, and none of its balls is $K$-convex. Both statements follow from the fact that the base measure $\mu$ has no atoms.

\begin{lemma}\label{lem:dual-zero}
Let $1\le r<\infty$. Then $E_r^*=\{0\}$. Moreover, every neighbourhood of $0$ in $E_r$ that is $K$-convex is $E_r$ itself; in particular, $E_r$ is not locally $K$-convex.
\end{lemma}

\begin{proof}
Let $\varphi\in L^r(\Z_\ell,K)^*$. Subdivide a clopen ball $B$ into $\ell^k$ equal subballs $B_i$. The ultrametric inequality gives
\[
|\varphi(\mathbf 1_B)|\le\max_i|\varphi(\mathbf 1_{B_i})|\le\|\varphi\|\bigl(\mu(B)/\ell^k\bigr)^{1/r}\longrightarrow0,
\]
so $\varphi$ vanishes on the indicators of clopen balls and hence on all clopen-simple functions. These are dense in $L^r(\Z_\ell,K)$: clopen sets form an algebra generating the Borel $\sigma$-algebra, so every measurable set can be approximated in measure by a clopen set, and every strongly measurable function is an a.e.\ limit of simple functions, which can be chosen to be dominated and therefore converge in $L^r$. Thus $\varphi=0$.

Let $\Phi\in E_r^*$. For each $a\in\cnull(\Z,K)$ the map $g\mapsto\Phi(ga)$ belongs to $L^r(\Z_\ell,K)^*$ and is therefore zero. In particular, $\Phi(f_je_j)=0$ for every $f\in E_r$ and every $j\in\Z$. Since the coordinate truncations $\sum_{|j|\le J}f_je_j$ converge to $f$ in $E_r$ by dominated convergence, it follows that $\Phi=0$.

A set is $K$-convex if it contains $\lambda f+\mu g$ whenever it contains $f,g$ and $|\lambda|,|\mu|\le1$. Let $B(0,\delta)$ be a ball in $E_r$ and let $f\in E_r$. For every $x\in\Z_\ell$ there is a clopen ball $B_x\ni x$ with $\int_{B_x}\|f\|^r\,d\mu\le\delta^r$, by absolute continuity of the integral. Compactness of $\Z_\ell$ gives a finite subcover, and the Boolean algebra generated by these finitely many balls is a finite clopen partition $\{E_i\}$ of $\Z_\ell$ with $\int_{E_i}\|f\|^r\,d\mu\le\delta^r$ for every $i$. Then $f=\sum_i\mathbf 1_{E_i}f$ is a finite sum of elements of $B(0,\delta)$, and a $K$-convex set containing $B(0,\delta)$ contains $f$. Since every neighbourhood of $0$ contains such a ball, the assertion follows.
\end{proof}

\section{Transitivity on \texorpdfstring{$L^r$}{Lr} and failure on \texorpdfstring{$L^\infty$}{Linfinity}}\label{sec:transitivity}

Fix $1\le r<\infty$ and let $E_r=L^r(\Z_\ell,\mu;\cnull(\Z,K))$ be the Bochner space introduced in Section~\ref{sec:weights}. Choose an integer $c\ge1$ (which serves as $c_S$ in Theorem~\ref{thm:main}) and let $S$, $V$, and $M_g$ ($g\in L^\infty(\Z_\ell,K)$) be the bounded operators provided by Proposition~\ref{prop:weights}. Since $\|S^n\|\le|\varrho|^{c\lfloor(n+1)^2/4\rfloor}$, the operator $S$ is norm-quasinilpotent. Moreover, $V$ and all multipliers $M_g$ commute with $S$, so every closed hyperinvariant subspace for $S$ is invariant under $V$ and every $M_g$.

The fibre decomposition is the step that converts pointwise information about the fibres into a statement about closed subspaces of $E_r$. Since $E_r$ has no nonzero continuous linear functionals (Lemma~\ref{lem:dual-zero}), the decomposition cannot be obtained from annihilators. It is obtained instead by measuring, on clopen balls shrinking to a point, the distance from a constant vector to the subspace. For $r<\infty$ this gives a complete description of the multiplier-invariant subspaces, and $S$-invariance then forces each fibre subspace to be a coordinate tail.

\begin{theorem}\label{thm:decomp}
Let $1\le r<\infty$, and let $M\subset E_r$ be a closed subspace invariant under all scalar multipliers $M_g$ ($g\in L^\infty(\Z_\ell,K)$). Then $M$ is decomposable: there exist measurable functions $d^*(\cdot,v):\Z_\ell\to[0,\infty)$ ($v\in\cnull(\Z,K)$) such that, setting $M_x=\{v\in\cnull(\Z,K):d^*(x,v)=0\}$, each $M_x$ is a closed subspace of $\cnull(\Z,K)$ and
\[
M=\{f\in E_r:f(x)\in M_x\ \text{for a.e.\ }x\in\Z_\ell\}.
\]
If $M$ is also $S$-invariant, then there is a measurable label $s:\Z_\ell\to\Z\cup\{\pm\infty\}$ such that $M_x=T_{s(x)}$ for a.e.\ $x\in\Z_\ell$ (with the conventions $T_{-\infty}=\cnull(\Z,K)$ and $T_{+\infty}=\{0\}$).
\end{theorem}

\begin{proof}
For a clopen ball $B\subset\Z_\ell$ and $v\in\cnull(\Z,K)$ (identified with the corresponding constant function), define
\[
\delta_B(v)=\mu(B)^{-1/r}\inf_{h\in M}\|\mathbf 1_B(h-v)\|_r,
\]
and set $d^*(x,v)=\limsup_{m\to\infty}\delta_{B_m(x)}(v)$, where $B_m(x)$ is the clopen ball of radius $\ell^{-m}$ centred at $x$. By the pointwise ultrametric inequality integrated over $B$, we have $\delta_B(v+w)^r\le\delta_B(v)^r+\delta_B(w)^r$ and $\delta_B(v)^r\le\delta_B(w)^r+\|v-w\|^r$ (hence $|\delta_B(v)-\delta_B(w)|\le\|v-w\|$). Since $h\mapsto ah$ preserves $M$ for $a\in K^\times$, we also have $\delta_B(av)=|a|\delta_B(v)$. All three properties pass to $d^*$, so each $M_x:=\{v:d^*(x,v)=0\}$ is a closed subspace of $\cnull(\Z,K)$, and each $d^*(\cdot,v)$ is measurable as a $\limsup$ of step functions.

We first record the differentiation property used in both directions: for every $f\in E_r$ and a.e.\ $x\in\Z_\ell$,
\begin{equation}\label{eq:lebesgue}
\lim_{m\to\infty}\frac{1}{\mu(B_m(x))}\int_{B_m(x)}\|f(y)-f(x)\|^r\,d\mu=0.
\end{equation}
Indeed, the essential range of $f$ lies in a separable closed subspace of $\cnull(\Z,K)$; fix a countable dense subset $\{v_i\}$ of that subspace. For each $i$, the function $y\mapsto\|f(y)-v_i\|^r$ is integrable, and the conditional expectation of this function with respect to the $\sigma$-algebra generated by the cosets of $\ell^m\Z_\ell$ is its average over the corresponding coset. Lévy's upward theorem therefore gives
\[
\frac{1}{\mu(B_m(x))}\int_{B_m(x)}\|f(y)-v_i\|^r\,d\mu\longrightarrow\|f(x)-v_i\|^r
\]
for a.e.\ $x$. Since there are countably many $i$, a single conull set of $x$ serves for all of them. For such $x$ and any $i$, the ultrametric inequality gives
\[
\|f(y)-f(x)\|^r\le\|f(y)-v_i\|^r+\|v_i-f(x)\|^r,
\]
and therefore
\[
\limsup_{m\to\infty}\frac{1}{\mu(B_m(x))}\int_{B_m(x)}\|f(y)-f(x)\|^r\,d\mu
\le 2\|v_i-f(x)\|^r.
\]
Since $f(x)$ lies in the closure of $\{v_i\}$ for a.e.\ $x$, the right-hand side can be made arbitrarily small, which proves \eqref{eq:lebesgue}.

First suppose $f\in M$. For a.e.\ $x$, \eqref{eq:lebesgue} and the choice $h=f$ in the definition of $\delta_{B_m(x)}(f(x))$ give $d^*(x,f(x))=0$, so $f(x)\in M_x$ a.e.

Conversely, let $f\in E_r$ satisfy $f(x)\in M_x$ a.e., and fix $\varepsilon>0$. Call a clopen ball $B\subset\Z_\ell$ \emph{good} if there exists $v_B\in\cnull(\Z,K)$ such that
\[
\mu(B)^{-1/r}\|\mathbf 1_B(f-v_B)\|_r<\varepsilon
\qquad\text{and}\qquad
\delta_B(v_B)<\varepsilon.
\]
By \eqref{eq:lebesgue}, the first inequality holds with $v_B=f(x)$ for all sufficiently small balls $B_m(x)$ at a.e.\ $x$; the second holds for all sufficiently small $B_m(x)$ because $f(x)\in M_x$ gives $\limsup_m\delta_{B_m(x)}(f(x))=0$. Thus for a.e.\ $x$ all sufficiently small balls $B_m(x)$ are good. Since the ancestors of any clopen ball form a finite chain up to $\Z_\ell$, every good ball is contained in a maximal good ball. By ultrametric nesting, distinct maximal good balls are disjoint; hence there are at most countably many of them, say $\{B_i\}$, and their union is conull. On each $B_i$, pick $h_i\in M$ with $\mu(B_i)^{-1/r}\|\mathbf 1_{B_i}(h_i-v_{B_i})\|_r<\varepsilon$. Then $\|\mathbf 1_{B_i}(h_i-f)\|_r\le 2\varepsilon\mu(B_i)^{1/r}$ and hence
\[
\sum_i\|\mathbf 1_{B_i}h_i\|_r^r
\le 2^{r-1}\sum_i\bigl(\|\mathbf 1_{B_i}f\|_r^r+(2\varepsilon)^r\mu(B_i)\bigr)
\le 2^{r-1}\bigl(\|f\|_r^r+(2\varepsilon)^r\bigr)<\infty.
\]
Thus $g:=\sum_i\mathbf 1_{B_i}h_i$ converges in $E_r$. Since finite partial sums lie in $M$ by multiplier invariance and $M$ is closed, we have $g\in M$. Moreover, $\|g-f\|_r^r=\sum_i\|\mathbf 1_{B_i}(h_i-f)\|_r^r\le(2\varepsilon)^r$. As $\varepsilon>0$ is arbitrary and $M$ is closed, $f\in M$. This proof uses no averaging or Hahn--Banach theorem, in contrast with the case $r=\infty$.

Finally, assume $M$ is also $S$-invariant. We show that $S_xM_x\subset M_x$ for every $x\in\Z_\ell$. Let $v\in M_x$ and fix an integer $J\ge1$. Since only finitely many $\beta_i$ occur with $|i|\le J+1$ and each is locally constant, we may choose $m_0$ so that $\beta_i$ is constant on $B=B_m(x)$ for all $m\ge m_0$ and all $|i|\le J+1$. For any $h\in M$ and $y\in B$:
\begin{itemize}
\item if $|j|\le J$, then $|(Sh(y)-S_xv)_j|=|\beta_{j-1}(x)||h_{j-1}(y)-v_{j-1}|\le\|h(y)-v\|$;
\item if $|j|>J$, then $|j-1|\ge J$, so $|\beta_{j-1}|\le|\varrho|^{cJ}$ everywhere and $|(Sh(y)-S_xv)_j|\le|\varrho|^{cJ}\max(\|h(y)\|,\|v\|)$.
\end{itemize}
By the ultrametric inequality, $\|h(y)\|\le\max(\|h(y)-v\|,\|v\|)$. Since $|\varrho|^{cJ}\le1$, combining the two cases yields the pointwise estimate
\[
\|Sh(y)-S_xv\|\le\max\bigl(\|h(y)-v\|,|\varrho|^{cJ}\|v\|\bigr)\qquad(y\in B).
\]
Raising to the $r$-th power, averaging over $B$, and taking the infimum over $h\in M$ (using $Sh\in M$) gives
\[
\delta_B(S_xv)^r\le\delta_B(v)^r+|\varrho|^{crJ}\|v\|^r.
\]
Taking $\limsup_{m\to\infty}$ and using $d^*(x,v)=0$, we obtain $d^*(x,S_xv)\le|\varrho|^{cJ}\|v\|$. Since $J\ge1$ is arbitrary, $S_xv\in M_x$.

By Proposition~\ref{prop:weights} and Theorem~\ref{thm:unicellular} (via the diagonal conjugation $\mathcal D_x$), each $M_x$ equals $T_{s(x)}$ for a unique $s(x)\in\Z\cup\{\pm\infty\}$. The label $s$ is measurable because $\{x:s(x)\le h\}=\{x:e_h\in M_x\}=\{x:d^*(x,e_h)=0\}$ for every $h\in\Z$.
\end{proof}

\begin{theorem}\label{thm:transitive}
For every $1\le r<\infty$, the operator $S$ has no nontrivial closed hyperinvariant subspace on $E_r$; equivalently, its commutant $\{S\}'$ is transitive.
\end{theorem}

\begin{proof}
Let $M\subset E_r$ be a nonzero closed hyperinvariant subspace, and choose a nonzero $f\in M$. Let $\{g_n\}_{n\ge1}$ enumerate the orbit of $f$ under the semigroup generated by $S$ and $V$, including the empty word, so that $f$ appears among the $g_n$. The orbit is countable because its elements are the values of words in two letters. Fix a strongly measurable representative of each $g_n$.

Since $Sg_n$ and $Vg_n$ again lie in the sequence $\{g_m\}$, each of the relations $(Sg_n)(x)=S_xg_n(x)$, $(Vg_n)(\theta x)=V_xg_n(x)$, and $g_n(x)\in\cnull(\Z,K)$ holds for a.e.\ $x$. Let $N$ be the union of $\Z$ and the countably many exceptional null sets for all these relations, and set
\[
X_0=\Z_\ell\setminus\bigcup_{k\in\Z}\theta^kN.
\]
Then $X_0$ is a conull, $\theta$-invariant subset of $X_*=\Z_\ell\setminus\Z$, and every relation above holds pointwise for all $x\in X_0$ and all $n\ge1$. For $x\in X_0$, define the closed subspace
\[
M_{0,x}=\overline{\operatorname{span}}_K\{g_n(x):n\ge1\}\subset\cnull(\Z,K).
\]
By continuity of $S_x$ and $V_x$, we have
\[
S_xM_{0,x}\subset M_{0,x}
\qquad\text{and}\qquad
V_xM_{0,x}\subset M_{0,\theta x}
\qquad(x\in X_0).
\]
Applying Theorem~\ref{thm:unicellular} via $\mathcal D_x$ yields a label $s_0(x)\in\Z\cup\{\pm\infty\}$ with $M_{0,x}=T_{s_0(x)}$ for every $x\in X_0$. For each $H\in\Z$, the measurable set
\[
A_H:=\{x\in\Z_\ell:\exists n\ge1,\ \exists j\le H\text{ with }g_n(x)_j\ne0\}
\]
agrees modulo null sets with $\{x\in X_0:s_0(x)\le H\}$: if $s_0(x)\le H$, then $e_H\in M_{0,x}$ so the generators cannot all vanish in coordinates $\le H$, while a nonzero coordinate $j\le H$ forces $s_0(x)\le j\le H$.

Now let $x\in X_0$. By Proposition~\ref{prop:weights}(2), if $s_0(x)$ is finite then
\[
T_{s_0(x)-1}=\overline{V_xT_{s_0(x)}}\subset M_{0,\theta x}=T_{s_0(\theta x)},
\]
so $s_0(\theta x)\le s_0(x)-1$; similarly, if $s_0(x)=-\infty$ then $\overline{V_x\cnull(\Z,K)}=\cnull(\Z,K)$ gives $s_0(\theta x)=-\infty$. In terms of the measurable representatives $A_H$, this means $A_{H+1}\subset\theta^{-1}A_H$ modulo null sets. Since $\theta$ preserves $\mu$ and $A_H\subset A_{H+1}$, we obtain
\[
\mu(A_H)=\mu(\theta^{-1}A_H)\ge\mu(A_{H+1})\ge\mu(A_H),
\]
so $\mu(A_H)$ is independent of $H$. Setting $A=\bigcap_{H\in\Z}A_H$, continuity of measure implies that
\[
\mu\Bigl(\Bigl(\bigcup_{H\in\Z}A_H\Bigr)\setminus A\Bigr)=0,
\]
i.e.\ the set of $x\in X_0$ where $s_0(x)$ is finite is null. Moreover, $\mu(A)>0$: otherwise $s_0=+\infty$ a.e., forcing $M_{0,x}=\{0\}$ a.e.\ and hence $f=0$ a.e., a contradiction.

Apply Theorem~\ref{thm:decomp} to $M$ itself: $M=\{g\in E_r:g(x)\in T_{s(x)}\text{ a.e.}\}$ for a measurable label $s$. Because every $g_n$ belongs to $M$, we have $M_{0,x}\subset T_{s(x)}$ and hence $s(x)\le s_0(x)$ for a.e.\ $x$. In particular, $s(x)=-\infty$ a.e.\ on $A$, so $M$ contains every function $g\in E_r$ supported on $A$.

Replacing $A$ by $A\cap X_*$ does not change its measure. Since $\mu(A)>0$ and $\theta$ is ergodic for $\mu$ \cite{Walters1982}, the $\theta^{-1}$-invariant (modulo null sets) union $\bigcup_{n\ge0}\theta^nA$ is conull. Partitioning it into disjoint sets $E_n=\theta^nA\setminus\bigcup_{k<n}\theta^kA$, dominated convergence reduces the proof of $M=E_r$ to showing that $M$ contains every $g\in E_r$ supported on $\theta^nA$ for each $n\ge0$.

Fix $n\ge0$ and $g\in E_r$ supported on $\theta^nA$. Note that $V^n$ sends functions supported on $A$ to functions supported on $\theta^nA$, via
\[
(V^nh)(\theta^nx)_{j-n}=B_j(x)h_j(x),
\qquad
B_j(x)=\prod_{t=0}^{n-1}b_{j-t}(\theta^tx).
\]
Because $A\subset X_*$ and $X_*$ is $\theta$-invariant, we have $B_j(x)\ne0$ for all $x\in A$ and $j\in\Z$. For integers $N,m\ge1$, define the measurable subset
\[
A_{N,m}=\Bigl\{x\in A:\min_{|j-n|\le N}|B_j(x)|\ge\frac{1}{m}\Bigr\},
\]
and define $h$ by
\[
h_j(x)=\begin{cases}
g_{j-n}(\theta^nx)/B_j(x) & (x\in A_{N,m},\ |j-n|\le N),\\
0 & \text{otherwise}.
\end{cases}
\]
We check that $h\in E_r$. On $X_*$ we have $b_j=\varrho^{s+e_j}$ with integer-valued $s$ and $e_j$, so $|B_j(x)|$ is an integer power of $|\varrho|$. On $A_{N,m}$ it lies in $[1/m,1]$, and therefore takes only the finitely many values $|\varrho|^q$ with $0\le q\le\lfloor\log m/(-\log|\varrho|)\rfloor$. Thus $\mathbf 1_{A_{N,m}}B_j^{-1}$ is a simple function. The functions $g_{j-n}\circ\theta^n$ are strongly measurable, and the product of a simple function with a strongly measurable function is strongly measurable. Hence each $h_j e_j$ is strongly measurable, and the finite sum $h=\sum_{|j-n|\le N}h_je_j$ lies in $E_r$, since $|h_j|\le m|g_{j-n}\circ\theta^n|$ and $\theta$ preserves $\mu$. As $h$ is supported on $A$, we have $h\in M$ and therefore $V^nh\in M$. By construction, $V^nh$ equals the truncation of $g$ to coordinates $|i|\le N$ and base set $\theta^nA_{N,m}$. Hence
\[
g-V^nh=\bigl(g-g\mathbf 1_{\{|i|\le N\}}\bigr)+\bigl(g\mathbf 1_{\{|i|\le N\}}-V^nh\bigr).
\]
Given $\varepsilon>0$, first choose $N$ large enough that the coordinate-tail term has $L^r$-norm less than $\varepsilon$ (by dominated convergence). With $N$ fixed, since $\bigcup_{m\ge1}A_{N,m}=A$, choose $m$ large enough that the measure of $\theta^n(A\setminus A_{N,m})$ is so small that the second term also has $L^r$-norm less than $\varepsilon$ (by absolute continuity of $\int\|g\|^r\,d\mu$). Since $M$ is closed, $g\in M$. Therefore $M=E_r$.
\end{proof}

The restriction $r<\infty$ in Theorem~\ref{thm:transitive} is essential.

\begin{proposition}\label{prop:linfty}
On $E_\infty=L^\infty_{\mathrm{ess}}(\Z_\ell,\mu;\cnull(\Z,K))$, the operator $S$ possesses a proper closed hyperinvariant subspace:
\[
M_{\mathrm{unif}}:=\{f\in E_\infty:\|f_j\|_{L^\infty(\Z_\ell)}\to0\text{ as }|j|\to\infty\}=\overline{S(E_\infty)}.
\]
\end{proposition}

\begin{proof}
That $M_{\mathrm{unif}}$ is a closed subspace follows from the inequality $\|f_j\|_\infty\le\max(\|f-f^{(k)}\|_\infty,\|f_j^{(k)}\|_\infty)$: if $f^{(k)}\in M_{\mathrm{unif}}$ converge to $f$ in $E_\infty$, letting $|j|\to\infty$ and then $k\to\infty$ gives $\|f_j\|_\infty\to0$.

Since $(Sf)_j=\beta_{j-1}f_{j-1}$ and $A_{j-1}(x)\ge c|j-1|\ge c|j|-c$ uniformly in $x$, we have $\|(Sf)_j\|_\infty\le|\varrho|^{c|j|-c}\|f\|_\infty$, so $S(E_\infty)\subset M_{\mathrm{unif}}$. Conversely, every finitely supported element $f=\sum_{|h|\le H}\varphi_he_h\in E_\infty$ belongs to $S(E_\infty)$, with preimage $\sum_{|h|\le H}(\varphi_h/\beta_{h-1})e_{h-1}$ (for each fixed $h$, $\sup_xA_{h-1}(x)<\infty$, so $\beta_{h-1}^{-1}\in L^\infty(\Z_\ell,K)$). Moreover, finitely supported functions are dense in $M_{\mathrm{unif}}$: after removing the countable union of null sets where $|f_j(x)|>\|f_j\|_\infty$, the truncation error satisfies $\sup_{|j|>H}|f_j(x)|\le\sup_{|j|>H}\|f_j\|_\infty\to0$ as $H\to\infty$. Thus $M_{\mathrm{unif}}=\overline{S(E_\infty)}$, which is automatically hyperinvariant for $S$.

To see that $M_{\mathrm{unif}}$ is proper, consider $f(x)=e_{v_\ell(x)}$ ($x\ne0$), where $v_\ell$ is the $\ell$-adic valuation. Then $f=\sum_{j\ge0}\mathbf 1_{\{v_\ell=j\}}e_j$ a.e.\ belongs to $E_\infty$, while $\|f_j\|_\infty=1$ for every $j\ge0$ because $\mu(\{v_\ell=j\})>0$. Note that $M_{\mathrm{unif}}$ is multiplier-invariant but admits no tail-label decomposition of the form in Theorem~\ref{thm:decomp}: since $e_h\in M_{\mathrm{unif}}$ for all $h\in\Z$, any such label $s$ would satisfy $s(x)\le h$ simultaneously for all $h\in\Z$ and a.e.\ $x$, forcing $s=-\infty$ a.e.\ and $M_{\mathrm{unif}}=E_\infty$.
\end{proof}

\begin{remark}[Non-compactoidness and structure of the commutant]\label{rem:commutant}
A subset $A$ of a non-Archimedean Banach space is \emph{compactoid} if for every $\varepsilon>0$ there exist finitely many vectors $a_1,\dots,a_N$ such that $A\subset B(0,\varepsilon)+\sum_{i=1}^NB_Ka_i$, where $B_K$ is the closed unit ball of $K$; an operator is compactoid \cite[Definition~8.3.1]{PerezGarciaSchikhof2010} if it maps bounded sets to compactoid sets. On ultrametric Banach spaces, an operator is compactoid if and only if it belongs to the operator-norm closure of the finite-rank operators \cite[Theorem~4.39]{vanRooij1978}. The space $E_r$ is neither ultrametric nor locally $K$-convex (Lemma~\ref{lem:dual-zero}), so we verify directly that $S$ is not compactoid.

Let $P_0:E_r\to L^r(\Z_\ell,K)$ be the $0$-th coordinate projection. Since $A_{-1}(x)=c$ for all $x$, the compression $P_0S$ sends $\varphi e_{-1}$ to $\varrho^c\varphi$ for every $\varphi\in L^r(\Z_\ell,K)$. Hence
\[
\varrho^cB_{L^r(\Z_\ell,K)}\subset P_0S(B_{E_r}).
\]
We show that the unit ball of $L^r(\Z_\ell,K)$ is not compactoid. Suppose that $B_{L^r}\subset B(0,\varepsilon)+\sum_{i=1}^NB_Ka_i$ with $\varepsilon<1/2$. Choose a clopen ball $B$ such that
\[
\max_i\|\mathbf 1_Ba_i\|_r<\frac{1}{2N};
\]
such a ball exists because $\int_{B_m(x)}|a_i|^r\,d\mu\to0$ as $m\to\infty$ for every $x$ and every $i$. For the unit vector $u=\mu(B)^{-1/r}\mathbf 1_B$, write $u=w+\sum_i\lambda_ia_i$ with $\|w\|_r\le\varepsilon$ and $|\lambda_i|\le1$. Then
\[
1=\|u\|_r\le\|\mathbf 1_Bw\|_r+\sum_i\|\mathbf 1_Ba_i\|_r<\frac12+\frac12,
\]
a contradiction. Thus $B_{L^r}$ is not compactoid, and neither is $\varrho^cB_{L^r}$. Subsets and bounded linear images of compactoid sets are compactoid, so the inclusion above implies that $S(B_{E_r})$ is not compactoid. Hence $S$ is not compactoid. The operator-norm distance from $S$ to the finite-rank operators is also explicit. Since $E_r^*=\{0\}$, every bounded finite-rank operator on $E_r$ is zero. Moreover $\|S\|=|\varrho|^c$, because $\|S_x\|=|\varrho|^{\min_jA_j(x)}=|\varrho|^c$ for every $x$. Consequently
\[
\operatorname{dist}\bigl(S,\{\text{\rm finite rank}\}\bigr)=\|S\|=|\varrho|^c.
\]
This aligns with \cite{Sliwa2026}, which claims that nonzero compactoid operators over locally compact fields possess hyperinvariant subspaces and leaves open only the radius-zero compactoid case over non-locally-compact fields; Theorem~\ref{thm:transitive} therefore complements \cite{Sliwa2008} rather than answering the compactoid problem.

We conclude with an informal summary of several conjectural observations on the full commutant $\{S\}'$ (none of which is proved or used in this paper; see Questions~\ref{q:open-norm-closure} and~\ref{q:open-commutant}). Let $c\ge1$ and $D>c$ be the integers from Proposition~\ref{prop:weights}. A \emph{monomial intertwiner} of base shift $m\in\Z$ and fibre shift $d\in\Z$ has the form $(Tf)(\theta^mx)_{j+d}=\tau_j(x)f(x)_j$ with measurable coefficients $\tau_j$ obeying the analogue of \eqref{eq:star}; for $(m,d)=(0,0)$ these are precisely the multipliers $M_g$. Heuristic calculations suggest that:
\begin{itemize}
\item nonzero monomial intertwiners with $(m,d)\ne(0,0)$ exist precisely when $cd+mD>0$, or $cd+mD=0$ with $m<0<d$;
\item $\{S\}'$ strictly contains both the norm closure and the strong-operator closure of the algebra $\mathcal A$ generated by $S$, $V$, and multipliers (for instance, a monomial intertwiner with $m=-1$ and $cd\ge D$ appears to lie at positive distance from $\mathcal A$ with no strongly approximating net);
\item on $E_\infty$, there may exist singular ``germ-type'' commutant elements depending only on the behaviour of inputs in arbitrarily small neighbourhoods of $0$, whereas on $E_r$ no such elements are expected (consistent with $E_r^*=\{0\}$);
\item on $E_r$, locally unbounded shifts such as $m(x)=1+v_\ell(x)$ (built piecewise on $\{v_\ell=t\}$ with wraparound-decay coefficients of conjectured optimal size $|\varrho|^{s_{m,d}(x)}$, $s_{m,d}(x)=\Theta(\ell^{5t_*(x,m)})$, $t_*(x,m)=\max_{1\le q\le m}v_\ell(x+q)$) appear to be bounded, to lie in the strong closure of $\mathcal A$, and to stay at positive distance from finite multiplier-shift sums; likewise, diagonal series $T=\sum_{d\ge0}M_{g_d}S^d$ are conjectured to satisfy $\|T\|=\sup_d\|M_{g_d}S^d\|$ and have distance $\limsup_d\|M_{g_d}S^d\|$ from their finite partial sums.
\end{itemize}
These remain open problems.
\end{remark}

\section{Open problems}\label{sec:open-problems}

Theorem~\ref{thm:main} is complete as stated. The problems below remain open; they concern the non-locally-compact compactoid case analysed in Appendix~\ref{sec:obstructions} and the structure of the commutant $\{S\}'$ of the operator constructed in Sections~\ref{sec:weights}--\ref{sec:transitivity}.

\begin{question}[\'Sliwa's Problems 8.1 and 8.2]\label{q:sliwa}
Let $K$ be a complete, nontrivially valued non-Archimedean field that is not locally compact.
\begin{enumerate}
\item[\textup{(8.1)}] Does every nonzero compactoid operator $V$ on $\cnull(\mathbb{N},K)$ possess a nontrivial closed invariant subspace?
\item[\textup{(8.2)}] Does every nonzero compactoid operator $V$ on $\cnull(\mathbb{N},K)$ possess a nontrivial closed hyperinvariant subspace? In particular, can local compactness in the positive compactoid results claimed in \cite{Sliwa2026} be weakened to spherical completeness or to a discrete valuation?
\end{enumerate}
According to the reductions claimed in \cite[Theorem~3.2]{Sliwa2026} (used here without independent verification), the remaining open case is an injective compactoid operator $V$ on $\cnull(\mathbb{N},K)$ with dense range and spectral radius $r(V)=0$. Our operator $S$ does not address either problem because it is not compactoid and $\operatorname{dist}(S,\{\text{finite rank}\})=|\varrho|^{c_S}$ (Remark~\ref{rem:commutant}).
\end{question}

Several more specific questions arising from Appendix~\ref{sec:obstructions} isolate natural mechanisms toward or against a counterexample to Question~\ref{q:sliwa}:
\begin{itemize}
\item \emph{Infinite-dimensional packet layers} (Question~\ref{q:flag}): Does there exist a compactoid, injective, dense-range, norm-quasinilpotent packet operator $S_j=\varrho^{j^2}U_j:H_j\to H_{j+1}$ on $\cnull(\Z;H_j)$ with infinite-dimensional layers $H_j$, compactoid injective dense-range maps $U_j$ ($\|U_j\|\le1$), and transitive commutant? By Theorem~\ref{thm:relative-rate}, no such example exists with a fixed finite-dimensional layer $H$ and invertible contractions $U_j$.
\item \emph{Uniform transitivity modulus} (Question~\ref{q:utm}): For a nonzero compactoid operator $V$ with $r(V)=0$ and approximately transitive commutant, does compactoidness upgrade the return supplied by Proposition~\ref{prop:utm}\textup{(ii)}, which lands in the ball $B$, to a return into a fixed smaller sub-ball $B'$? An affirmative answer would rule out transitive commutants in the remaining case of Question~\ref{q:sliwa} via Proposition~\ref{prop:utm}\textup{(i)}.
\item \emph{Mixing and the Sylvester equation} (Questions~\ref{q:mixing} and~\ref{q:sylvester}): Can a compactoid, injective, dense-range, norm-quasinilpotent operator on $\cnull(\mathbb{N},\mathbb{C}_p)$ have transitive commutant by mixing residue classes? More specifically, does the layer-coupling Sylvester equation \eqref{eq:sylvester} admit a bounded solution $V=(V^{(j)})$ with $\inf_{j,\xi}\|V^{(j)}e_{j,\xi}\|>0$ under the decay profile $\|S_j\|\le|\varrho|^{c|j|}$?
\end{itemize}

Finally, two problems concern the full commutant $\{S\}'$ of the operator $S$ from Theorem~\ref{thm:main}. Let $\mathcal A\subset\{S\}'$ denote the unital algebra generated by $S$, $V$, and the multipliers $M_g$ ($g\in L^\infty(\Z_\ell,K)$). For $m,d\in\Z$, let $T_{m,d}$ denote a monomial intertwiner of base shift $m$ and fibre shift $d$ as in Remark~\ref{rem:commutant}; thus $T_{0,0}$ is a multiplier and $T_{0,1}=S$ for the choice $\tau_j=\beta_j$. Call an element of $\{S\}'$ \emph{diagonal} if it is a strongly convergent series $\sum_{d\ge0}M_{g_d}S^d$; \emph{monomial} if it is a finite sum of monomial intertwiners; \emph{locally shifted} if it is a finite sum of pieces $\mathbf 1_UM_gT_{m,d}$ with $U\subset\Z_\ell$ clopen; and \emph{countably locally shifted} if it is a strongly convergent sum $\sum_i\mathbf 1_{U_i}M_{g_i}T_{m_i,d_i}$ over countably many pairwise disjoint clopen sets $U_i\subset\Z_\ell$.

\begin{question}[Norm closure of $\mathcal A$]\label{q:open-norm-closure}
Give an explicit description of the operator-norm closure $\overline{\mathcal A}$ inside $\{S\}'$ on $E_r$ ($1\le r<\infty$): characterize which diagonal, monomial, locally shifted, and countably locally shifted elements lie in $\overline{\mathcal A}$, and determine the distance from such elements to $\overline{\mathcal A}$ in terms of their coefficients.
\end{question}

\begin{question}[Structure of the full commutant]\label{q:open-commutant}
Verify or refute the heuristic assertions summarized in Remark~\ref{rem:commutant}, and determine whether diagonal, monomial, (countably) locally shifted, and---on $E_\infty$---germ-type pieces exhaust $\{S\}'$. Specifically:
\begin{enumerate}
\item[\textup{(i)}] \emph{Monomial classification.} For $(m,d)\ne(0,0)$, a nonzero monomial intertwiner of base shift $m$ and fibre shift $d$ exists if and only if $cd+mD>0$, or $cd+mD=0$ with $m<0<d$.
\item[\textup{(ii)}] \emph{Strictness of closures.} $\{S\}'$ strictly contains both the norm closure and the strong-operator closure of $\mathcal A$; in particular, a monomial intertwiner with $m=-1$ and $cd\ge D$ lies at positive distance from $\mathcal A$ and admits no strongly approximating net in $\mathcal A$.
\item[\textup{(iii)}] \emph{Singular elements on $E_\infty$.} Formulate a rigorous definition of germ-type elements at $0$, and determine whether such elements exist in $\{S\}'$ on $E_\infty$ while failing to exist on $E_r$.
\item[\textup{(iv)}] \emph{Locally unbounded propagation and strong density.} Locally unbounded shifts such as $m(x)=1+v_\ell(x)$ with wraparound-decay coefficients define bounded elements of $\{S\}'$ on $E_r$; finite sums of locally shifted pieces are strongly dense in the diagonal elements, with pointwise optimal coefficient bound $|\varrho|^{s_{m,d}(x)}$.
\end{enumerate}
\end{question}

\appendix
\section{Obstructions in the non-locally-compact case}\label{sec:obstructions}

This appendix is independent of the proof of Theorem~\ref{thm:main}. Throughout it, $\mathbb{N}=\Z_{\ge0}$. Recall that a subset $A$ of a non-Archimedean Banach space is \emph{compactoid} if for every $\varepsilon>0$ there exist finitely many vectors $a_1,\dots,a_N$ such that $A\subset B(0,\varepsilon)+\sum_{i=1}^NB_Ka_i$ (where $B_K$ is the closed unit ball of $K$). A bounded operator is \emph{compactoid} \cite[Definition~8.3.1]{PerezGarciaSchikhof2010} if it maps bounded sets to compactoid sets; equivalently, on an ultrametric Banach space it lies in the operator-norm closure of the finite-rank operators \cite[Theorem~4.39]{vanRooij1978}. On $\cnull$, this is equivalent to the matrix tail condition $\lim_{i\to\infty}\sup_j|a_{ij}|=0$ for $a_{ij}=(Te_j)_i$ \cite[Theorem~8.1.9]{PerezGarciaSchikhof2010}.

As recalled in Question~\ref{q:sliwa}, the unverified preprint \cite{Sliwa2026} claims that nonzero compactoid operators over locally compact fields have hyperinvariant subspaces, and reduces the non-locally-compact case (Problem~8.2 there, via its claimed Theorem~3.2) to an injective, dense-range compactoid operator $V$ on $\cnull(\mathbb{N},K)$ with spectral radius $r(V)=0$. Below we record five obstructions clarifying why the most natural constructions and positive arguments fall short in that regime.

\subsection{The preorder obstruction: lattice encodings}

A natural first attempt to make the construction of Sections~\ref{sec:weights}--\ref{sec:transitivity} compactoid is to discretise the base $\Z_\ell$ into a countable orbit (or residue classes in an infinite residue field) and add a growing complexity exponent so that the shift weights tend to zero. The following theorem rules out every such injective weighted shift.

\begin{theorem}\label{thm:preorder}
Let $X$ be a set, $\sigma:X\to X$ an injective map, and $\beta_x\in K^\times$ weights such that $Se_x=\beta_xe_{\sigma(x)}$ defines a bounded operator on $E=\cnull(X,K)$. Suppose there exists $a\in\sigma(X)$ whose forward orbit $\{\sigma^N(a):N\ge0\}$ is infinite and satisfies $\beta_{\sigma^N(a)}\to0$ as $N\to\infty$ (as happens whenever $S$ is compactoid and $\sigma$ has an infinite forward orbit through a point of $\sigma(X)$). Then $S$ admits a nontrivial closed hyperinvariant subspace.
\end{theorem}

\begin{proof}
Define a preorder $\preceq$ on $X$ by
\[
x\preceq y\quad\Longleftrightarrow\quad
\sup_{N\ge1}\prod_{k=0}^{N-1}\Bigl|\frac{\beta_{\sigma^k(y)}}{\beta_{\sigma^k(x)}}\Bigr|<\infty.
\]
Reflexivity is immediate, and transitivity follows by multiplying ratios. For any $T\in\{S\}'$, write $Te_x=\sum_{y\in X}t_{y,x}e_y$. Comparing the $e_{\sigma(y)}$-coefficients in $STe_x=TSe_x$ and using injectivity of $\sigma$ yields $\beta_yt_{y,x}=\beta_xt_{\sigma(y),\sigma(x)}$, so by induction
\[
|t_{\sigma^N(y),\sigma^N(x)}|
=|t_{y,x}|\prod_{k=0}^{N-1}\Bigl|\frac{\beta_{\sigma^k(y)}}{\beta_{\sigma^k(x)}}\Bigr|
\qquad(N\ge1).
\]
Since the left-hand side is bounded by $\|T\|$, we have $t_{y,x}=0$ whenever $x\npreceq y$.

Choose $a=\sigma(b)\in\sigma(X)$ satisfying the hypothesis, let $U=\{y\in X:a\preceq y\}$, and let $M_U=\overline{\operatorname{span}}_K\{e_y:y\in U\}$. Then $M_U\ne\{0\}$ since $e_a\in M_U$. It is also proper:
\[
\prod_{k=0}^{N-1}\Bigl|\frac{\beta_{\sigma^k(b)}}{\beta_{\sigma^k(a)}}\Bigr|
=\frac{|\beta_b|}{|\beta_{\sigma^{N-1}(a)}|}\longrightarrow\infty\qquad(N\to\infty),
\]
so $a\npreceq b$ and $e_b\notin M_U$. Finally, if $x\in U$, $T\in\{S\}'$, and $t_{y,x}\ne0$, then $a\preceq x\preceq y$, whence $y\in U$ and $Te_x\in M_U$. By continuity of $T$ and density of finitely supported vectors in $M_U$, we conclude that $TM_U\subset M_U$.
\end{proof}

Notice that Theorem~\ref{thm:preorder} uses no drift or slope computation; it excludes oscillating drifts and arbitrary residue-class labellings simultaneously. Any counterexample in the remaining compactoid case must therefore mix basis directions by superposition rather than permuting them.

\subsection{Uniform transitivity modulus and the Baire return property}

On the positive side, the non-Archimedean analogue of the uniformity step in Lomonosov's theorem \cite{Lomonosov1973} identifies what the failure of local compactness costs. Suppose $V\ne0$ is compactoid with $r(V)=0$ and has no nontrivial closed hyperinvariant subspace. Then $\{V\}'$ is approximately transitive: for every $x\ne0$, the closure of $\{Ax:A\in\{V\}'\}$ is a nonzero closed hyperinvariant subspace, hence equals the whole space.

Fix $x_0$ with $Vx_0\ne0$ and let $B$ be a closed ball centred at $x_0$ of positive radius $\rho<\min(\|x_0\|,\|Vx_0\|/\|V\|)$. By the ultrametric inequality, every $x\in B$ satisfies $\|x\|=\|x_0\|$ and $\|Vx\|=\|Vx_0\|>0$.

\begin{definition}
We say that the \emph{uniform transitivity modulus} (UTM) holds (for $B$) if there exist $M<\infty$ and a sub-ball $B'\subset B$ such that for every $x\in B'$ there is $A\in\{V\}'$ with $\|A\|\le M$ and $AVx\in B'$.
\end{definition}

\begin{proposition}\label{prop:utm}
\textup{(i)} If $r(V)=0$, then UTM fails.
\textup{(ii)} If $V$ has no nontrivial closed hyperinvariant subspace, then a weaker return property holds: there exist $M<\infty$ and a sub-ball $B'\subset B$ such that
\[
B'\subset\{x\in B:\exists A\in\{V\}'\text{ with }\|A\|\le M\text{ and }AVx\in B\}.
\]
\end{proposition}

\begin{proof}
(i) Assuming UTM, pick $x_0'\in B'$ and iterate $x_{n+1}=A_nVx_n\in B'$ with $A_n\in\{V\}'$ and $\|A_n\|\le M$. Commutativity gives $x_n=(A_{n-1}\cdots A_0)V^nx_0'$, so $\|x_n\|\le M^n\|V^n\|\|x_0'\|$. However, $\|x_n\|=\|x_0\|>0$ for all $n$, while $r(V)=0$ forces $M^n\|V^n\|\to0$, a contradiction.

(ii) For each integer $M\ge1$, set $F_M=\{x\in B:\exists A\in\{V\}'\text{ with }\|A\|\le M\text{ and }AVx\in B\}$. Each $F_M$ is closed in $B$: if $x_k\in F_M$ converge to $x\in B$ with witnesses $A_k\in\{V\}'$ ($\|A_k\|\le M$, $A_kVx_k\in B$), then $\|A_kVx-A_kVx_k\|\le M\|V\|\|x-x_k\|\le\rho$ for large $k$, whence $A_kVx\in B$ by the ultrametric inequality and thus $x\in F_M$. By approximate transitivity applied to $Vx\ne0$, we have $B=\bigcup_{M\ge1}F_M$. By Baire's theorem, some $F_M$ has nonempty interior in $B$, and in the ultrametric topology this interior contains a sub-ball $B'\subset B$. Thus $B'\subset F_M$.
\end{proof}

Over a locally compact field, relative compactness of $V(B)$ upgrades pointwise boundedness to a uniform $M$ and yields UTM, contradicting Proposition~\ref{prop:utm}(i). Over $\mathbb{C}_p$, the Teichm\"uller lifts form an infinite $1$-separated set in the unit ball, so compactoid operators need not send bounded sets to relatively compact ones, and the pointwise transitivity costs can blow up along residue classes. Classical Fredholm determinant theory \cite[Chapter~6]{Schikhof1984} offers no immediate substitute at $r(V)=0$, where one expects the determinant to be identically $1$.

\begin{question}\label{q:utm}
Let $V\ne0$ be compactoid with $r(V)=0$ and approximately transitive commutant. Does compactoidness upgrade the return property of Proposition~\ref{prop:utm}\textup{(ii)}, in which $AVx$ lies in $B$, to UTM, in which $AVx$ lies in the smaller ball $B'$? An affirmative answer would eliminate the remaining open case of Question~\ref{q:sliwa} via Proposition~\ref{prop:utm}\textup{(i)}.
\end{question}

\subsection{The conserved quantity: monotone profiles leave a half-plane}

Compactoidness can coexist with a bounded backward intertwiner, yet a monotone weight profile creates a conserved quantity that produces hyperinvariant half-planes. On $E=\cnull(\Z\times\mathbb{N},\mathbb{C}_p)$, set $s=j+n$ and $A_s=p^{s^2+1}$. Define exponents $e_s=s$ for $s\ge0$ and $e_{-m}=-m/(m+1)$ for $m\ge1$, and pick $\beta_s\in\mathbb{C}_p^\times$ with $|\beta_s|=|p|^{e_s}$ (taking $\beta_s=p^s$ for $s\ge0$ and a root of $X^{m+1}-p^{-m}=0$ for $s=-m<0$). Consider
\[
Se_{j,n}=a_{j,n}e_{j+1,n},
\qquad
Ve_{j,n}=b_{j,n}e_{j-1,n+1},
\]
where $b_{j,n}=\beta_{j+n}$ and $a_{j,n}=A_{j+n}(\beta_{s+1}/\beta_s)^n$. Then $SV=VS$, $V$ is bounded, and $q_s:=|\beta_{s+1}/\beta_s|<1$ implies $|a_{j,n}|=|A_s|q_s^n\to0$ as $|(j,n)|\to\infty$, so $S$ is compactoid, injective, and has dense range. Since $|a_{j,n}|\le|p|^{s^2+1}$ and $\sum_{t=0}^{k-1}(s+t)^2\ge k(k^2-1)/12$ for all $s\in\Z$, we have
\[
\|S^k\|\le|p|^{k+k(k^2-1)/12},
\]
so $r(S)=0$. The backward intertwiner $V$ pushes coordinate tails $T_h=\{x:x_{j,n}=0\text{ for }j<h\}$ to $T_{h-1}$ (so tails are not hyperinvariant), but preserves $s=j+n$.

\begin{proposition}\label{prop:halfplane}
For the operator $S$ above, every half-plane $M_H=\{x\in E:x_{j,n}=0\text{ whenever }j+n<H\}$ ($H\in\Z$) is a nontrivial closed hyperinvariant subspace.
\end{proposition}

\begin{proof}
Let $T\in\{S\}'$ have matrix entries $t_{(j',n'),(j,n)}$. Putting $s=j+n$, $s'=j'+n'$, and $r=s'-s$, the commutation relation $ST=TS$ gives $t_{(j'+1,n'),(j+1,n)}=(a_{j',n'}/a_{j,n})t_{(j',n'),(j,n)}$, and by induction
\[
\bigl|t_{(j'+N,n'),(j+N,n)}\bigr|
=|t_{(j',n'),(j,n)}|
\prod_{k=0}^{N-1}\Bigl|\frac{A_{s+r+k}}{A_{s+k}}\Bigr|
\cdot
\frac{|\beta_{s+r+N}/\beta_{s+r}|^{n'}}{|\beta_{s+N}/\beta_s|^n}.
\]
The first product equals $|p|^{rN^2+O(N)}$, because $\sum_{k=0}^{N-1}[(s+r+k)^2-(s+k)^2]=rN^2+O(N)$. Since $|e_{t+N}-e_t|\le N+1$ for all $t\in\Z$, the logarithm to base $|p|$ of the second factor is $O(N)$ for fixed $n,n'$. If $r<0$, the $rN^2$ term dominates and the product tends to $+\infty$, forcing $t_{(j',n'),(j,n)}=0$ because matrix entries are bounded by $\|T\|$. Thus $Te_{j,n}\in M_H$ whenever $e_{j,n}\in M_H$, and by continuity and density $TM_H\subset M_H$.
\end{proof}

\begin{question}\label{q:mixing}
Does there exist an injective, dense-range, compactoid operator $S$ on $\cnull(\mathbb{N},\mathbb{C}_p)$ with $r(S)=0$ whose commutant is transitive? Theorem~\ref{thm:preorder} and Proposition~\ref{prop:halfplane} rule out permutation shifts and the monotone-profile model with conserved quantity $j+n$; within these ans\"atze, mixing residue classes by superposition and oscillating profiles remain to be tested.
\end{question}

\subsection{The Sylvester equation for mixing \texorpdfstring{ans\"atze}{ansatze}}\label{sec:sylvester}

To examine mixing by superposition, write $E=\cnull(\Z;H)$ with $H=\cnull(\Xi,K)$, where $\Xi$ is a nonempty countable set, let $H_j$ be the $j$-th copy of $H$, and consider layer maps $S_j:H_j\to H_{j+1}$ and backward intertwiner maps $V^{(j)}:H_j\to H_{j-1}$. The commutation relation $SV=VS$ takes the Sylvester form
\begin{equation}\label{eq:sylvester}
S_{j-1}V^{(j)}=V^{(j+1)}S_j\qquad(j\in\Z).
\end{equation}
The descent mechanism of Section~\ref{sec:transitivity} additionally requires $\sup_j\|V^{(j)}\|<\infty$ and a uniform lower bound $\inf_{j,\xi}\|V^{(j)}e_{j,\xi}\|\ge\delta>0$. Throughout, let $c\ge1$ be an integer and $\varrho\in K$ with $0<|\varrho|<1$.

\begin{proposition}[Shell telescoping]\label{prop:shell}
Let $d:\Xi\to\mathbb{N}$ be a complexity function, $De_\xi=\varrho^{d(\xi)}e_\xi$, and $S_j=\varrho^{c|j|}DU_jD$, where each $U_j$ preserves every shell $H^{(t)}=\overline{\operatorname{span}}_K\{e_\xi:d(\xi)=t\}$ and acts as a surjective isometry on $H^{(t)}$. If $V=(V^{(j)})$ satisfies \eqref{eq:sylvester} and $\sup_j\|V^{(j)}\|<\infty$, then $V^{(j)}=0$ for all $j$.
\end{proposition}

\begin{proof}
Let $\Pi_t$ be the coordinate projection onto $H^{(t)}$ and put $W_j^{s,t}=\Pi_sV^{(j)}\Pi_t$. On $H^{(t)}$ we have $S_j=\varrho^{c|j|+2t}U_j^{(t)}$ with $U_j^{(t)}$ a surjective isometry. Compressing \eqref{eq:sylvester} by $\Pi_s$ and $\Pi_t$ and taking operator norms gives
\[
\|W_{j+1}^{s,t}\|=|\varrho|^{c(|j-1|-|j|)+2(s-t)}\|W_j^{s,t}\|.
\]
The exponent equals $e_-:=c+2(s-t)$ for $j\le0$ and $e_+:=e_--2c$ for $j\ge1$. If $e_->0$, iterating toward $j\to-\infty$ gives $\|W_{-N}^{s,t}\|=|\varrho|^{-Ne_-}\|W_0^{s,t}\|\to\infty$ unless $W_0^{s,t}=0$. If $e_-\le0$, then $e_+<0$, and iterating toward $j\to+\infty$ forces $W_1^{s,t}=0$, hence $W_0^{s,t}=0$. Thus all shell blocks vanish, and by continuity and density $V^{(j)}=0$ for all $j$.
\end{proof}

\emph{Diagonal packet-constant ansatz.} Suppose instead that $S_j=\varrho^{c|j|}E_{j+1}U_jE_j$ with $E_j=\operatorname{diag}(\varrho^{e_j(\xi)})$ ($e_j(\xi)\in\Z_{\ge0}$) and $U_j$ shell-preserving surjective isometries preserving a partition of $\Xi$ into finite packets. For an intertwiner $V^{(j)}=U_{j-1}^{-1}G_j$ with $G_j=\operatorname{diag}(\varrho^{\gamma_j(\xi)})$ ($\gamma_j(\xi)\in\Z$), assuming $e_j$ and $\gamma_j$ are constant on each packet, \eqref{eq:sylvester} reduces on any fixed packet orbit to
\begin{equation}\label{eq:diagonal}
\gamma_{j+1}-\gamma_j=c(|j-1|-|j|)+e_{j-1}-e_{j+1}.
\end{equation}
Here $\|V^{(j)}e_{j,\xi}\|=|\varrho|^{\gamma_j(\xi)}$, so boundedness together with a descent lower bound requires $\gamma_j$ to stay bounded above and below. Yet summing \eqref{eq:diagonal} over $j=1,\dots,J$ yields
\[
\gamma_{J+1}-\gamma_1=-cJ+e_0+e_1-e_J-e_{J+1}\le -cJ+e_0+e_1\longrightarrow-\infty,
\]
a contradiction. (Keeping $\gamma_j$ bounded would force $e_J+e_{J+1}=-cJ+O(1)$, destroying the decay of $S_J$.)

\begin{proposition}[No finite-rank intertwiners]\label{prop:finiterank}
If $S$ is injective and $r(S)=0$, then $\{S\}'$ contains no nonzero finite-rank operator.
\end{proposition}

\begin{proof}
Suppose $T\in\{S\}'$ has nonzero finite-dimensional range $R$. Then $SR\subset R$, and $S|_R$ is injective, hence invertible on $R$. Setting $c_R=\|(S|_R)^{-1}\|^{-1}>0$, we have $\|S^n\|\ge\|S^n|_R\|\ge c_R^n$ for all $n\ge1$, contradicting $r(S)=0$.
\end{proof}

\begin{proposition}[Open versus closed chains]\label{prop:chains}
On a packet orbit, let $S_j=\alpha_jU_j$ and $V^{(j)}=\beta_jU_{j-1}^{-1}$ with surjective isometries $U_j$ and scalars $\alpha_j\in K^\times$, $\beta_j\in K$, so that \eqref{eq:sylvester} reads $\beta_{j+1}/\beta_j=\alpha_{j-1}/\alpha_j$.
\begin{enumerate}
\item[\textup{(i)}] \emph{Open chain:} if $\alpha_j=\varrho^{c|j|}$ ($j\in\Z$), no solution $\beta_j$ is bounded above and bounded away from $0$.
\item[\textup{(ii)}] \emph{Closed chain:} if the indices are cyclic modulo $L\ge1$, nonzero solutions $\beta_j\in K$ exist, but the cyclic direct-sum operator $S_{\mathrm{cyc}}$ on $\bigoplus_{j\bmod L}H_j$ satisfies $r(S_{\mathrm{cyc}})=\bigl(\prod_{j\bmod L}|\alpha_j|\bigr)^{1/L}>0$ (and likewise $r(S)\ge r(S_{\mathrm{cyc}})>0$ whenever this orbit appears as an invariant restriction of a larger operator $S$).
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Multiplying the recurrence over $j=1,\dots,J$ gives $|\beta_{J+1}/\beta_1|=|\alpha_0/\alpha_J|=|\varrho|^{-cJ}\to\infty$. (ii) Around a cycle the ratios $\alpha_{j-1}/\alpha_j$ multiply to $1$, so setting $\beta_0=1$ generates a nonzero solution. Moreover, $S_{\mathrm{cyc}}^L$ acts on each summand as $\prod_{j\bmod L}\alpha_j$ times a surjective isometry, giving $\|S_{\mathrm{cyc}}^{kL}\|=\bigl(\prod_j|\alpha_j|\bigr)^k$ and hence $r(S_{\mathrm{cyc}})=\bigl(\prod_j|\alpha_j|\bigr)^{1/L}>0$.
\end{proof}

The preceding calculations indicate that the obstruction is cumulative: a bounded-below backward intertwiner shifting the orbit $j\mapsto j-1$ forces $\sup_J|\alpha_0/\alpha_J|<\infty$, in tension with $\alpha_J\to0$. Heuristically, if mixing at complexity $t$ occurs in packets $P_t$ of size $N_t=|P_t|$ carrying a logarithmic potential $\psi_t$ of oscillation $\Delta\psi_t=\max_{P_t}\psi_t-\min_{P_t}\psi_t$, cancellation without degenerating to the diagonal/shell case suggests the scaling window $N_t\Delta\psi_t=O(1)$.

\begin{question}\label{q:sylvester}
Let $E=\cnull(\Z;H)$ with $H=\cnull(\Xi,K)$, where $\Xi$ is a nonempty countable set. Do there exist layer maps $S_j:H_j\to H_{j+1}$ with $\|S_j\|\le|\varrho|^{c|j|}$ for some integer $c\ge1$, and uniformly bounded operators $V^{(j)}:H_j\to H_{j-1}$ with kernels $B_j(\theta,\xi)$ satisfying $\sup_{j,\theta,\xi}|B_j(\theta,\xi)|<\infty$ and $B_j(\theta,\xi)\to0$ as $\theta\to\infty$ (and likewise for the kernels $S_j(\theta,\xi)$), such that the ultrametrically convergent coupling equation
\[
\sum_\eta S_{j-1}(\theta,\eta)B_j(\eta,\xi)
=\sum_\eta B_{j+1}(\theta,\eta)S_j(\eta,\xi)
\qquad(j\in\Z,\ \theta,\xi\in\Xi)
\]
holds, the assembled operator $S$ is compactoid, injective, with dense range and $r(S)=0$, and $\inf_{j,\xi}\|V^{(j)}e_{j,\xi}\|\ge\delta>0$? (Note that a positive answer supplies a descent intertwiner, though passing from descent to transitivity of $\{S\}'$ would still require a suitable fibre decomposition.)
\end{question}

\subsection{Flag rotation and the linear-spread bound}\label{sec:flag}

We now analyse how much ill conditioning (or flag rotation) inside mixing packets is required to overcome a quadratic layer profile. Consider the packet model $E=\cnull(\Z;H)$, where $H\ne\{0\}$ is a finite-dimensional Banach space over $K$ and the layer maps are
\[
S_j=\varrho^{j^2}U_j:H_j\longrightarrow H_{j+1}\qquad(j\in\Z),
\]
with each $H_j$ a copy of $H$ and each $U_j:H_j\to H_{j+1}$ invertible with $\|U_j\|=1$. Define the \emph{spread} of the $j$-th packet as
\[
\delta_j:=\frac{\log\|U_j^{-1}\|}{\log|\varrho|^{-1}}\ge0,
\]
so that $\|U_j^{-1}\|=|\varrho|^{-\delta_j}$. Because $\dim H<\infty$ and $\|S_j\|\le|\varrho|^{j^2}\to0$ as $|j|\to\infty$, the assembled operator $S$ is compactoid, injective, has dense range, and is norm-quasinilpotent ($\|S^k\|\le|\varrho|^{k^3/12-O(k)}$). (When $H$ is infinite-dimensional, invertibility of $U_j$ conflicts with compactoidness of $S$, since compressing $S$ to a single layer recovers a nonzero multiple of $U_j$.)

Given $T\in\{S\}'$, write $T_{i,j}=P_iTJ_j:H_j\to H_i$ for its block entries ($J_j$ inclusion, $P_i$ projection). A block $T_{j-\Delta,j}$ with $\Delta>0$ is a \emph{downgrade block} of size $\Delta$. Define the slope subspaces
\[
M_H=\{x\in E:x_j=0\text{ for all }j<H\}\qquad(H\in\Z).
\]

\begin{proposition}[Linear-spread bound]\label{prop:flag}
Suppose the packet model satisfies $\delta_j\le c|j|+C_0$ for all $j\in\Z$, for constants $c\ge0$ and $C_0\in\R$. Then every $T\in\{S\}'$ satisfies $T_{j-\Delta,j}=0$ for all $j\in\Z$ and all integers $\Delta>c/2$. In particular:
\begin{itemize}
\item if $c<2$, every $M_H$ ($H\in\Z$) is a nontrivial closed hyperinvariant subspace;
\item for general $c$, putting $L=\lfloor c/2\rfloor$, we have $T(M_H)\subset M_{H-L}$ for all $T\in\{S\}'$ and $H\in\Z$.
\end{itemize}
\end{proposition}

\begin{proof}
Commutativity $ST=TS$ gives $S_iT_{i,j}=T_{i+1,j+1}S_j$, and hence
\[
T_{i+1,j+1}=S_iT_{i,j}S_j^{-1}=\varrho^{i^2-j^2}U_iT_{i,j}U_j^{-1}.
\]
Because $\|U_j\|=1$ and $\|U_i^{-1}\|=|\varrho|^{-\delta_i}$, we have $\|T_{i,j}\|\le\|T_{i,j}U_j^{-1}\|\le|\varrho|^{-\delta_i}\|U_iT_{i,j}U_j^{-1}\|$, so
\[
\|T_{i+1,j+1}\|\ge|\varrho|^{i^2-j^2+\delta_i}\|T_{i,j}\|.
\]
For $i=j-\Delta$, we have $i^2-j^2=-2\Delta j+\Delta^2$. Iterating $K$ steps from a fixed pair $(i,j)$ yields
\[
\|T_{i+K,j+K}\|
\ge|\varrho|^{\sum_{t=0}^{K-1}[-2\Delta(j+t)+\Delta^2+\delta_{j-\Delta+t}]}\|T_{i,j}\|.
\]
Applying $\delta_{j-\Delta+t}\le c|j-\Delta+t|+C_0$ bounds the exponent above by $-(2\Delta-c)\bigl(Kj+K(K-1)/2\bigr)+C_1K$, where $C_1$ depends only on $j,\Delta,c,C_0$. Thus
\[
\|T_{i+K,j+K}\|\ge|\varrho|^{-(2\Delta-c)(Kj+K(K-1)/2)+C_1K}\|T_{i,j}\|.
\]
If $\Delta>c/2$, the exponent tends to $-\infty$ as $K\to\infty$, so the uniform bound $\|T_{i+K,j+K}\|\le\|T\|$ forces $T_{i,j}=0$. The assertions for $M_H$ follow immediately on finitely supported vectors and hence on $M_H$ by continuity and density.
\end{proof}

When $c\ge2$, downgrade blocks of size $\Delta\le c/2$ may survive Proposition~\ref{prop:flag}, so the slope subspaces themselves need not be hyperinvariant. Nevertheless, a rate-theoretic subspace sandwiched between two slope subspaces is always hyperinvariant.

\begin{theorem}[Rate subspace]\label{thm:rate}
Consider the packet model $S_j=\varrho^{j^2}U_j:H_j\to H_{j+1}$ on $E=\cnull(\Z;H)$, where $H\ne\{0\}$ is a Banach space over $K$, each $U_j$ is invertible with $\|U_j\|=1$, and $\delta_j\le c|j|+C_0$ for constants $c\ge0$, $C_0\in\R$. Set
\[
e_n(x)=\frac{-\log\|S^nx\|}{-\log|\varrho|},
\qquad
r(x)=\liminf_{n\to\infty}\frac{e_n(x)-n^3/3}{n^2}
\qquad(x\ne0),
\]
with $r(0)=+\infty$. For every $\theta\in\R$, the set $M_\theta=\{x\in E:r(x)\ge\theta\}$ is a hyperinvariant subspace satisfying\begin{equation}\label{eq:rate-sandwich}
M_{H_+}\subset M_\theta\subset M_{H_-},
\qquad
H_+=\Bigl\lceil\theta+\tfrac12\Bigr\rceil,
\quad
H_-=\Bigl\lceil\theta+\tfrac12-\tfrac c2\Bigr\rceil.
\end{equation}
Thus $\overline{M_\theta}$ is a nontrivial closed hyperinvariant subspace obeying the same sandwich. If $\dim H<\infty$, then $M_\theta$ itself is closed.
\end{theorem}

\begin{proof}
By the ultrametric inequality, $e_n(x+y)\ge\min(e_n(x),e_n(y))$, so $r(x+y)\ge\min(r(x),r(y))$. For $\lambda\in K^\times$, $e_n(\lambda x)-e_n(x)$ is independent of $n$, giving $r(\lambda x)=r(x)$. For $T\in\{S\}'$, the estimate $\|S^nTx\|=\|TS^nx\|\le\|T\|\|S^nx\|$ gives $e_n(Tx)\ge e_n(x)-O_T(1)$, so $r(Tx)\ge r(x)$. Hence $M_\theta$ and $\overline{M_\theta}$ are hyperinvariant subspaces.

For the sandwich \eqref{eq:rate-sandwich}, note that $(S^nx)_{j+n}=\varrho^{\sum_{t=0}^{n-1}(j+t)^2}U_{j+n-1}\cdots U_jx_j$, where
\[
\sum_{t=0}^{n-1}(j+t)^2=\frac{n^3}{3}+\Bigl(j-\frac12\Bigr)n^2+O_j(n).
\]
If $x\in M_H$, then for large $n$ this quadratic in $j$ (whose vertex lies at $-(n-1)/2$) attains its minimum on $\{j\ge H\}$ at $j=H$. Since $\|U_i\|=1$, we obtain
\[
\|S^nx\|\le|\varrho|^{n^3/3+(H-1/2)n^2+O_H(n)}\|x\|,
\]
so $r(x)\ge H-\frac12$. Taking $H=H_+$ yields $M_{H_+}\subset M_\theta$.

Conversely, if $x_j\ne0$, then $\|U_i^{-1}\|=|\varrho|^{-\delta_i}$ gives
\[
\|S^nx\|\ge\|(S^nx)_{j+n}\|\ge|\varrho|^{\sum_{t=0}^{n-1}(j+t)^2+\sum_{t=0}^{n-1}\delta_{j+t}}\|x_j\|.
\]
Since $\sum_{t=0}^{n-1}\delta_{j+t}\le\frac{c}{2}n^2+O_{j,c,C_0}(n)$, we get $r(x)\le j-\frac12+\frac{c}{2}$. Hence $x\in M_\theta$ forces $j\ge\theta+\frac12-\frac{c}{2}$, i.e.\ $j\ge H_-$, so $M_\theta\subset M_{H_-}$.

Because $M_{H_-}$ is closed, $M_{H_+}\subset\overline{M_\theta}\subset M_{H_-}$, showing that $\overline{M_\theta}$ is nontrivial and proper (as $H\ne\{0\}$). If $\dim H<\infty$, then the quotient $M_{H_-}/M_{H_+}$ is finite-dimensional, so the image of $M_\theta$ in it is closed, and therefore its preimage $M_\theta$ is closed in $M_{H_-}$ and in $E$.
\end{proof}

It is convenient to interpret $b(x):=-r(x)$ ($b(0)=-\infty$) as a Busemann function along the forward orbits $S^nx$.

\begin{lemma}[Busemann descent]\label{lem:busemann}
In the setting of Theorem~\ref{thm:rate}, let $b(x)=-r(x)$ for $x\ne0$ and $b(0)=-\infty$. Then:
\begin{enumerate}
\item $b(\lambda x)=b(x)$ for $\lambda\in K^\times$, and $b(x+y)\le\max(b(x),b(y))$;
\item $b(Sx)=b(x)-1$ for every $x\in E$ (with the convention $b(0)=-\infty$);
\item $b(Tx)\le b(x)$ for every $T\in\{S\}'$ and every $x\in E$.
\end{enumerate}
\end{lemma}

\begin{proof}
Properties (1) and (3) were proved in Theorem~\ref{thm:rate}. For (2), if $x\ne0$, then $S$ is injective and $e_n(Sx)=e_{n+1}(x)$. Writing $u_m=(e_m(x)-m^3/3)/m^2$, we have
\[
\frac{e_n(Sx)-n^3/3}{n^2}=\frac{(n+1)^3-n^3}{3n^2}+\Bigl(\frac{n+1}{n}\Bigr)^2u_{n+1}.
\]
The first term tends to $1$ and the positive factor $((n+1)/n)^2$ tends to $1$, so taking $\liminf_{n\to\infty}$ yields $r(Sx)=r(x)+1$ in $[-\infty,+\infty]$, i.e.\ $b(Sx)=b(x)-1$.
\end{proof}

The linear-spread hypothesis in Theorem~\ref{thm:rate} actually controls only the accumulated spread $D(j,n):=\sum_{t=0}^{n-1}\delta_{j+t}$. Whenever
\begin{equation}\label{eq:cesaro-finite}
\liminf_{n\to\infty}\frac{D(0,n)}{n^2}=:L<\infty,
\end{equation}
one also has $\liminf_{n\to\infty}D(j,n)/n^2\le L$ for every fixed $j\in\Z$, so the proof of Theorem~\ref{thm:rate} carries through verbatim with $c/2$ replaced by $L$. Indeed, since $\delta_i\ge0$, for $j\ge0$ we have
\[
D(j,n)\le D(0,j+n),
\]
and therefore $\liminf_nD(j,n)/n^2\le\liminf_nD(0,j+n)/(j+n)^2=L$. For $j=-k<0$, the identity $D(-k,n+k)=D(-k,k)+D(0,n)$ gives
\[
\frac{D(-k,n)}{n^2}\le\frac{D(-k,n+k)}{n^2}
=\frac{D(-k,k)}{n^2}+\frac{D(0,n)}{n^2},
\]
and taking $\liminf_n$ gives the same conclusion. Escaping Theorem~\ref{thm:rate} therefore requires the Ces\`aro-superlinear condition
\begin{equation}\label{eq:cesaro}
\lim_{n\to\infty}\frac{D(0,n)}{n^2}=+\infty.
\end{equation}
In particular, sparse pointwise spikes such as $\delta_{2^k}=4^k$ ($\delta_j=0$ otherwise) satisfy $\limsup_j\delta_j/j=\infty$ yet obey $D(0,K)\le\frac43K^2$ and $D(0,2^{m+1})/(2^{m+1})^2\to1/3$, so \eqref{eq:cesaro-finite} still holds and forces a rate subspace.

The same cumulative comparison works for general packet profiles. Suppose $E=\cnull(\Z;H_j)$ with nonzero Banach spaces $H_j$ and layer maps $S_j:H_j\to H_{j+1}$ satisfying
\begin{equation}\label{eq:packet-bounds}
|\varrho|^{a_j+\delta_j}\|x\|\le\|S_jx\|\le|\varrho|^{a_j}\|x\|
\qquad(x\in H_j,\ j\in\Z)
\end{equation}
for real sequences $(a_j)$ and $(\delta_j\ge0)$ with $\inf_j a_j>-\infty$ (ensuring that $S$ is bounded, while \eqref{eq:packet-bounds} implies injectivity). Set
\[
\Phi(j,n)=\sum_{t=0}^{n-1}a_{j+t},
\qquad
D(j,n)=\sum_{t=0}^{n-1}\delta_{j+t}.
\]
Given a scale $\psi:\mathbb{N}\to(0,\infty)$ with $\psi(n)\to+\infty$, define the \emph{payment spectrum} and \emph{lower layer slope}
\begin{align*}
p_j&=\liminf_{n\to\infty}\frac{\Phi(j,n)+D(j,n)-\Phi(0,n)}{\psi(n)},\\
s_H&=\liminf_{n\to\infty}\frac{\inf_{j\ge H}\Phi(j,n)-\Phi(0,n)}{\psi(n)},
\end{align*}
and set $r_\psi(x)=\liminf_{n\to\infty}(e_n(x)-\Phi(0,n))/\psi(n)$ ($r_\psi(0)=+\infty$) and $M_{\theta,\psi}=\{x\in E:r_\psi(x)\ge\theta\}$.

\begin{theorem}[Cumulative-spread rate theorem]\label{thm:cumulative}
Under \eqref{eq:packet-bounds}, for every scale $\psi$ with $\psi(n)\to+\infty$ and every $\theta\in\R$, $M_{\theta,\psi}$ is a hyperinvariant subspace satisfying
\begin{equation}\label{eq:cumulative-sandwich}
s_{H_+}\ge\theta\implies M_{H_+}\subset M_{\theta,\psi},
\qquad
p_j<\theta\ \forall j<H_-\implies M_{\theta,\psi}\subset M_{H_-}.
\end{equation}
In particular, if there exist $\psi$, $\theta$, and $H_-\le H_+$ such that
\begin{equation}\label{eq:payment-criterion}
s_{H_+}\ge\theta
\qquad\text{and}\qquad
p_j<\theta\ \text{for every }j<H_-,
\end{equation}
then $\overline{M_{\theta,\psi}}$ is a nontrivial closed hyperinvariant subspace sandwiched between $M_{H_+}$ and $M_{H_-}$. If each $H_j$ is finite-dimensional, then $M_{\theta,\psi}$ is already closed.
\end{theorem}

\begin{proof}
Subspace structure and hyperinvariance follow as in Theorem~\ref{thm:rate}, since $O_T(1)=o(\psi(n))$. Iterating \eqref{eq:packet-bounds} gives $\|S^nx\|\le|\varrho|^{\inf_{j\ge H_+}\Phi(j,n)}\|x\|$ for $x\in M_{H_+}$, hence $r_\psi(x)\ge s_{H_+}$. Conversely, if $x_j\ne0$, then $\|S^nx\|\ge\|(S^nx)_{j+n}\|\ge|\varrho|^{\Phi(j,n)+D(j,n)}\|x_j\|$, yielding $r_\psi(x)\le p_j$; thus $x\in M_{\theta,\psi}$ forces $x_j=0$ whenever $p_j<\theta$. This proves \eqref{eq:cumulative-sandwich}. Under \eqref{eq:payment-criterion}, $M_{H_+}\subset\overline{M_{\theta,\psi}}\subset M_{H_-}$ gives nontriviality and properness, and finite-dimensionality of $M_{H_-}/M_{H_+}$ yields closedness of $M_{\theta,\psi}$ when $\dim H_j<\infty$.
\end{proof}

In the value-group-aligned diagonal model $H_j=K^2$, $S_j=\operatorname{diag}(\alpha_j,\alpha_j\lambda_j)$ with $|\alpha_j|=|\varrho|^{a_j}$ and $|\lambda_j|=|\varrho|^{\delta_j}$, the weak direction at layer $j$ achieves rate exactly $p_j$, so \eqref{eq:payment-criterion} is optimal among criteria depending solely on $(\Phi,D)$. Similarly, for $S_j=\alpha_jU_j$ with $|\alpha_j|=|\varrho|^{a_j}$ and invertible norm-$1$ maps $U_j$ of spread $\delta_j$, iterating the conjugation identity from Proposition~\ref{prop:flag} shows that a nonzero downgrade block $T_{j-\Delta,j}$ forces
\begin{equation}\label{eq:cumulative-budget}
\sup_{K\ge1}\sum_{t=0}^{K-1}\bigl[(a_{j+t}-a_{j-\Delta+t})-\delta_{j-\Delta+t}\bigr]<\infty.
\end{equation}
For $a_j=j^2$, this is again optimal locally at large layers: on $H=K^2$ with aligned packets $U_j=\operatorname{diag}(1,\varrho^{\delta_j})$ and $\delta_j=\lceil c|j|\rceil$, the recurrence $\gamma_{j+1}-\gamma_j=(j-\Delta)^2-j^2+\delta_{j-\Delta}=(c-2\Delta)j+O(1)$ sends $\gamma_j\to+\infty$ whenever $c>2\Delta$, giving bounded downgrade blocks $\beta_jE_{2,1}$ for all large $j$ (though assembling them globally as $j\to-\infty$ is a separate problem).

We also note a simple algebraic constraint on nilpotent descent (such as a single intertwiner strictly lowering a finite flag):

\begin{proposition}[Nilpotent descent]\label{prop:nilpotent}
Let $S$ be a bounded operator and $B\in\{S\}'$ satisfy $B^m=0$ and $B^{m-1}\ne0$ for some $m\ge2$. Then $\overline{B^{m-1}E}$ is a nontrivial closed subspace invariant under $S$ and under $\{B\}'$ (though not necessarily under all of $\{S\}'$).
\end{proposition}

\begin{proof}
Every $T\in\{B\}'$ preserves $B^{m-1}E$ and hence its closure. The closure is nonzero because $B^{m-1}\ne0$, and proper because $B$ vanishes on it.
\end{proof}

We now combine the Ces\`aro-finite and aligned-frame obstructions before showing that, for a fixed finite-dimensional layer $H$, the spread hypothesis can in fact be dropped altogether.

\begin{theorem}[Positive assembly: Ces\`aro-finite or aligned frame]\label{thm:assembly}
In the packet model $S_j=\varrho^{j^2}U_j:H_j\to H_{j+1}$ on $E=\cnull(\Z;H)$, with $0<\dim H<\infty$, $\|U_j\|=1$, and $U_j$ invertible, suppose at least one of the following holds:
\begin{enumerate}
\item[\textup{(i)}] $\liminf_{n\to\infty}D(0,n)/n^2<\infty$;
\item[\textup{(ii)}] there exist invertible maps $R_j:H\to H$ with $\sup_j(\|R_j\|+\|R_j^{-1}\|)<\infty$ and operators $D_j:H\to H$, diagonal in a fixed basis of $H$ with nonzero entries of absolute value $\le1$, such that $U_j=R_{j+1}D_jR_j^{-1}$ for all $j\in\Z$.
\end{enumerate}
Then $S$ has a nontrivial closed hyperinvariant subspace.
\end{theorem}

\begin{proof}
Case (i) follows directly from Theorem~\ref{thm:rate} and \eqref{eq:cesaro-finite}, taking $M_\theta$ for any $\theta\in\R$ with $H_+=\lceil\theta+\frac12\rceil$ and $H_-=\lceil\theta+\frac12-L\rceil$, where $L=\liminf_{n\to\infty}D(0,n)/n^2$.

In case (ii), $R=\bigoplus_{j\in\Z}R_j$ is a bounded invertible operator on $E$, and $\widetilde S:=R^{-1}SR$ has layer maps $\varrho^{j^2}D_j$. Since $\sup_j(\|R_j\|+\|R_j^{-1}\|)<\infty$, both $R$ and $R^{-1}$ are bounded. Using the coefficient isomorphism $\Phi:\cnull(\Z;H)\to\cnull(\Z\times\{1,\dots,\dim H\},K)$ determined by the fixed diagonalising basis, $\Phi\widetilde S\Phi^{-1}$ is a bounded injective monomial weighted shift with weights $\beta_{j,i}=\varrho^{j^2}d_{j,i}$ satisfying $|\beta_{j,i}|\le|\varrho|^{j^2}\to0$ as $j\to+\infty$. By Theorem~\ref{thm:preorder}, $\Phi\widetilde S\Phi^{-1}$ has a nontrivial closed hyperinvariant subspace $\widetilde M_0$. Transporting back gives the nontrivial closed hyperinvariant subspace $M=R\Phi^{-1}\widetilde M_0$ for $S$.
\end{proof}

Finally, subtracting the common growth term $f(0,n)$ before dividing by $n^2$ removes the Ces\`aro hypothesis entirely when $H$ is a fixed finite-dimensional space.

\begin{theorem}[Relative rate in finite dimension]\label{thm:relative-rate}
In the packet model $S_j=\varrho^{j^2}U_j:H_j\to H_{j+1}$ on $E=\cnull(\Z;H)$, with $0<\dim H<\infty$, $\|U_j\|\le1$, and $U_j$ invertible, $S$ has a nontrivial closed hyperinvariant subspace with no hypothesis on the spread $\delta_j$.
\end{theorem}

\begin{proof}
Set $q=|\varrho|^{-1}$, $P_{j,n}=U_{j+n-1}\cdots U_j$, and
\[
f(j,n)=-\log_q\|P_{j,n}\|,\quad
p_n^{(j)}(v)=-\log_q\|P_{j,n}v\|,\quad
e_n(x)=-\log_q\|S^nx\|
\]
(with $e_n(0)=+\infty$). Define the relative rate and corresponding subspace
\[
R(x)=\liminf_{n\to\infty}\frac{e_n(x)-n^3/3-f(0,n)}{n^2},
\qquad
M_0=\{x\in E:R(x)\ge0\},
\]
with $R(0)=+\infty$. As in Theorem~\ref{thm:rate}, the ultrametric inequality and commutation with $\{S\}'$ imply that $M_0$ and $\overline{M_0}$ are hyperinvariant subspaces.

\emph{Translation estimate.} For any fixed integer $J\ge0$, the identities
\[
P_{J,n}=P_{0,J+n}P_{0,J}^{-1},
\qquad
P_{0,J+n}=P_{n,J}P_{0,n}
\]
give
\[
\|P_{J,n}\|\le\|P_{0,J+n}\|\,\|P_{0,J}^{-1}\|,
\qquad
\|P_{0,J+n}\|\le\|P_{0,n}\|,
\]
since $\|P_{n,J}\|\le1$. Combining the two inequalities yields
\begin{equation}\label{eq:translation}
f(J,n)\ge f(0,J+n)-\log_q\|P_{0,J}^{-1}\|\ge f(0,n)-C_J,
\quad
C_J:=\log_q\|P_{0,J}^{-1}\|<\infty.
\end{equation}

\emph{Nontriviality.} Let $x\ne0$ be supported in a single layer $J\ge1$ with value $v\in H$. Using $\sum_{t=0}^{n-1}(J+t)^2=n^3/3+(J-\frac12)n^2+O_J(n)$ and \eqref{eq:translation}, we obtain
\begin{align*}
e_n(x)&=\frac{n^3}{3}+\Bigl(J-\frac12\Bigr)n^2+O_J(n)+p_n^{(J)}(v)\\
&\ge\frac{n^3}{3}+\Bigl(J-\frac12\Bigr)n^2+O_J(n)+f(0,n)-C_J-\log_q\|v\|.
\end{align*}
Hence $R(x)\ge J-\frac12>0$, so $M_0\ne\{0\}$.

\emph{Properness.} Define
\[
\varepsilon_0(v,n)=p_n^{(0)}(v)-f(0,n)
=-\log_q\frac{\|P_{0,n}v\|}{\|P_{0,n}\|}
\]
for $v\ne0$ and $\varepsilon_0(0,n)=+\infty$. Since $S^n$ sends distinct layers to distinct layers, every $x\in E$ satisfies
\[
e_n(x)\le\frac{n^3}{3}-\frac12n^2+O(n)+f(0,n)+\varepsilon_0(x_0,n),
\]
where $x_0=P_0x$ is the layer-$0$ component of $x$. Thus $M_0\subset P_0^{-1}(F)$, where
\[
F=\Bigl\{v\in H:\liminf_{n\to\infty}\frac{\varepsilon_0(v,n)}{n^2}\ge\frac12\Bigr\}.
\]
The ultrametric inequality yields $\varepsilon_0(v+w,n)\ge\min(\varepsilon_0(v,n),\varepsilon_0(w,n))$, and $\varepsilon_0(\lambda v,n)=\varepsilon_0(v,n)-\log_q|\lambda|$ for $\lambda\in K^\times$, so $F$ is a subspace of $H$. Since $\dim H<\infty$, $F$ is closed.

We claim that $F\subsetneq H$. Assume otherwise, so that $H=\bigcup_{m\ge1}E_m$, where
\[
E_m=\bigl\{v\in H:\varepsilon_0(v,n)\ge n^2/4-m\text{ for all }n\ge1\bigr\}.
\]
Because each $P_{0,n}$ is invertible, $\varepsilon_0(\cdot,n)$ is continuous on $H\setminus\{0\}$ and equals $+\infty$ at $0$; hence each $E_m$ is closed in $H$. By Baire's theorem, some $E_m$ contains an open ball $B(v_0,\rho)$.

The quantity $\varepsilon_0(\cdot,n)$ is not scale invariant, and the unit sphere need not be norming for $P_{0,n}$. For example, let $K=\Q_p$, $H=\Q_p^2$ with
\[
\|(x,y)\|=\max\bigl(|x|,p^{-1/2}|y|\bigr),
\]
and $P=\operatorname{diag}(1,p)$. Then $\|P\|=p$, whereas $\|Pu\|\le p^{1/2}$ for every unit vector $u$. We therefore rescale. Put
\[
\eta(v,n):=\varepsilon_0(v,n)+\log_q\|v\|
=-\log_q\frac{\|P_{0,n}v\|}{\|P_{0,n}\|\,\|v\|}
\qquad(v\ne0).
\]
Then $\eta(v,n)\ge0$, $\eta(\lambda v,n)=\eta(v,n)$, and
\[
\inf_{v\ne0}\eta(v,n)=0
\qquad(n\ge1),
\]
the last identity being the definition of the operator norm.

For every $w$ with $\|w\|<\rho$, both $v_0$ and $v_0+w$ lie in $E_m$, so
\[
\varepsilon_0(w,n)\ge\min\bigl(\varepsilon_0(v_0+w,n),\varepsilon_0(v_0,n)\bigr)\ge\frac{n^2}{4}-m
\qquad(n\ge1).
\]
Fix $\lambda_0\in K^\times$ with $0<|\lambda_0|<1$. Given $v\ne0$, choose $j\in\Z$ with
\[
|\lambda_0|^j<\frac{\rho}{\|v\|}\le|\lambda_0|^{j-1}
\]
and put $\lambda=\lambda_0^j$. Then $|\lambda_0|\rho\le\|\lambda v\|<\rho$, and hence
\[
\eta(v,n)=\eta(\lambda v,n)
=\varepsilon_0(\lambda v,n)+\log_q\|\lambda v\|
\ge\frac{n^2}{4}-m+\log_q(|\lambda_0|\rho).
\]
Thus $\inf_{v\ne0}\eta(v,n)\ge n^2/4-m+\log_q(|\lambda_0|\rho)$ for every $n$, contradicting $\inf_{v\ne0}\eta(v,n)=0$ for large $n$. Hence $F$ is a proper closed subspace of $H$, and therefore $\overline{M_0}\subset P_0^{-1}(F)\subsetneq E$.
\end{proof}

\begin{remark}\label{rem:remaining-cell}
The proof of Theorem~\ref{thm:relative-rate} rests on two assumptions: $\dim H<\infty$, which gives the closedness of $F$, and invertibility of $U_j$, which gives \eqref{eq:translation}. Baire's theorem is applied to the complete space $H$ and does not require finite dimension. The contraction condition $\|U_j\|\le1$ is used only to make $f(0,\cdot)$ nondecreasing, and the argument places no restriction on the spread $\delta_j$. It does not address varying finite layer dimensions, non-invertible finite-dimensional maps, profiles other than $j^2$, or non-packet operators. Within the quadratic-profile packet ansatz, the natural remaining regime is infinite-dimensional layers:
\end{remark}

\begin{question}\label{q:flag}
Does there exist a packet model $S_j=\varrho^{j^2}U_j:H_j\to H_{j+1}$ on $E=\cnull(\Z;H_j)$ with infinite-dimensional layers $H_j$, where each $U_j$ is compactoid (hence not bounded below), injective, with dense range and $\|U_j\|\le1$, such that the assembled operator $S$ is compactoid, injective, with dense range and $r(S)=0$, and $S$ has no nontrivial closed hyperinvariant subspace?
\end{question}

\section*{Acknowledgments}

AI models, mainly Muse (Meta), Claude (Anthropic) and Gemini (Google), were used to assist with mathematical arguments, exposition, reference searches and computer verification. The author takes full responsibility for the content of this paper.

\end{document}